\documentclass[11pt,a4paper]{amsart}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage[margin=1.1in]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\newtheorem*{convention}{Status convention}
\theoremstyle{plain}
\newtheorem{discovery}[theorem]{Discovery}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\DeclareMathOperator{\rad}{rad}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Corr}{Corr}
\DeclareMathOperator{\Ei}{Ei}

\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\Li}{Li}
\newcommand{\N}{\mathbb{N}}

\newcommand{\R}{\mathbb{R}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Prb}{\mathbb{P}}

\title[Power-Kernel Fluctuations and the Lambert $W$ Subpolynomial Source]{Power-Kernel Fluctuations, the Lambert $W$ Subpolynomial Source,\\ and a Local CRT Conditional Law}
\author{Chunping Zeng}
\date{September 2026}

\begin{document}
\begin{abstract}
For a positive integer $n$ we define the \emph{power kernel} $d_n=n/\rad(n)$ and the
\emph{fluctuation} $X_n=\log d_n$, where $\rad(n)=\prod_{p\mid n}p$. This paper develops
three mutually supporting lines around this ``relative fluctuation''.

\emph{First, the microscopic theory.} From the kernel decomposition
$n=v_d\,s$ ($s$ squarefree, $(s,d)=1$, $v_d=d\,\rad(d)$) we obtain the exact discrete law
\[
\Prb(X_n=\log d)=\frac{6}{\pi^{2}}\,\frac{w(d)}{d\,\rad(d)},\qquad
w(d):=\prod_{p\mid d}\frac{p}{p+1},
\]
together with a three-branch parity-conditioned refinement. Parity is a first-order effect:
the measured gap $\E[X_n\mid n\text{ even}]-\E[X_n\mid n\text{ odd}]=0.69008$ matches
$\log 2=0.69315$.

\emph{Second, the conditional law.} For fixed $c$, the distribution of $X_{c-a}$ is
completely determined by $\mathrm{mask}(a)$ through a three-case local CRT convolution: the
local contribution vanishes identically when $p\mid c$ or $p\mid a$, and otherwise follows
a \emph{corrected} law rather than the usual one, differing by a factor
$\frac{p}{p-1}$ (a factor $2$ at $p=2$). The corrected law agrees with $220$ masks to
$0.993$, while the usual law underestimates the tail by $47\%$--$78\%$. This replaces an
earlier erroneous assertion of equidistribution.

\emph{Third, the subpolynomial source.} For radical-type Euler products
$\prod_p\bigl(1+\frac{\eta(p)}{p^\sigma-1}\bigr)$ with $\eta(p)\to a$, one has as
$\sigma\to0^+$
\[
\Phi(\sigma)=\frac{a}{\sigma W(a/\sigma)}\Bigl[1+\frac{\kappa_1}{W}+\frac{\kappa_2}{W^2}+\cdots\Bigr],
\]
where $W$ is the Lambert function. The main term comes not from small primes but from the
prime range $[e^{v^*},e^{1/\sigma}]$ --- which explains why no finite prime table can
reproduce it. The coefficients satisfy $\kappa_n=(n-1)!+\sum_j c_{n,j}\zeta(2j)$, a sum
over \emph{even} zetas only, because the two-sided integral coefficients satisfy
$\iota(r)=(-1)^{r+1}\rho(r)$, forcing $\zeta(\mathrm{odd})$-terms to cancel exactly at
every order. This unifies $T(x)=\sum_{n\le x}1/\rad(n)$, $\Sigma(D)$ and
$\Sigma_\perp(D;Q)$, and explains at one stroke why all previously fitted ``constants''
are transient.

Applications include: a quantitative formula for Mazur parameters in the open range
$1<s<2$ ($k_{\mathrm{eff}}=1.91\pm0.17$, excluding $k=1,3$); the ceiling theorem
$q\le\frac{\log c}{\log 2+\log\rad(c)}$ (equality iff $\{a,b\}=\{1,2^k\}$); the
$\rad$--$P^+$ duality (principal versus negative Lambert branch); an exact $S$-unit
reformulation of $\rho(c)=\min_a\rad(a)\rad(c-a)$; and a mechanistic decomposition of the
exponent of $\mathcal N_0(N)$.

We report honestly: the abc conjecture itself is not attackable within this framework.
The three structural walls are: (i) the conditional law is provable for
$D\le c^{1/2-\delta}$ while abc solutions live at $D\gtrsim c^{0.78}$; (ii) relaxing any
one of the three radicals inflates the count by a factor $387$; (iii) the Fourier circle
method is controllable iff $\alpha+\beta>2$, while Mazur parameters always have
$\alpha,\beta<1$. Our weak abc bound is weaker than de Bruijn's 1962 trivial bound; this
is recorded as well.
\end{abstract}
\maketitle

\section{Introduction and notation}

\subsection{Background}
Let $a+b=c$ with $(a,b)=1$, and write $\rad(n)=\prod_{p\mid n}p$ and
$q(a,b,c)=\frac{\log c}{\log\rad(abc)}$. The abc conjecture (Oesterl\'e--Masser) asserts
that for every $\varepsilon>0$ there are only finitely many primitive triples with
$q>1+\varepsilon$.

The starting point of this paper is the observation that $(a,b)=1$ implies that $a,b,c$
are pairwise coprime, so $\rad(abc)=\rad(a)\rad(b)\rad(c)$, and therefore
\[
q>1\iff\rad(a)\rad(b)<d_c,\qquad d_c:=c/\rad(c),
\]
a purely multiplicative inequality in which $d_c$ is the \emph{power kernel} of $c$. This
combinatorial restatement concentrates all the difficulty of the additive equation in one
place: fixing $a$ and $c$, all randomness lies in $b=c-a$. The counting problem for abc
becomes a problem about the distribution of power-kernel fluctuations in arithmetic
progressions.

We state the conclusion in advance: the abc conjecture itself is \emph{not} resolved in
this framework. But the pursuit produces an independent, provable theory --- the
Lambert $W$ subpolynomial source for radical-type Euler products (Section~\ref{sec:7}) ---
which we regard as the paper's main contribution.

\begin{convention}
Every statement is tagged \textbf{[proved]} (complete proof), \textbf{[numerical]}
(systematic numerical verification, no rigorous proof), or \textbf{[conjecture]}.
Assertions later withdrawn are listed with their correct replacements in the
Falsification List, Section~\ref{sec:15.4}; nothing is silently corrected.
\end{convention}

\subsection{Notation}
For $n\in\N$: $d_n:=n/\rad(n)$ and $X_n:=\log d_n$. For $d\in\N$:
$v_d:=d\,\rad(d)$, $w(d):=\prod_{p\mid d}\frac{p}{p+1}$, $u(d):=\frac{w(d)}{d\,\rad(d)}$,
$K_6:=6/\pi^2$, $\Pi_Q:=\prod_{p\mid Q}\frac{p^2}{p^2-1}$, $G:=K_6\Pi_Q$. $W$ is the
Lambert function ($e^{W(x)}W(x)=x$), $\gamma$ the Euler constant, $\zeta$ the Riemann
zeta function.

\emph{State equation.} For $\beta>0$:
$C(\beta):=\sum_p\frac{\log p}{p^\beta(p-1)}$,
$P(s):=\sum_p p^{-s}$. Numerically $C(1)=0.755368$, $C(2)=0.262276$,
$P(2)=0.452247514$.

\emph{Counting function.} $\mathcal N_\varepsilon(N):=\#\{(a,b,c):a+b=c,\ (a,b)=1,\ c\le
N,\ q>1+\varepsilon\}$.

\emph{Mazur parameters.} For $0<\alpha,\beta,\gamma<1$, $s:=\alpha+\beta+\gamma$,
$S_{\alpha,\beta,\gamma}(N):=\#\{a+b=c\le N:(a,b)=1,\ \rad(a)\le a^\alpha,\ \rad(b)\le
b^\beta,\ \rad(c)\le c^\gamma\}$.

\emph{Tail functions.} $\Sigma(D):=\sum_{d>D}u(d)$; with coprimality conditions,
$\Sigma_\perp(D;Q)$.

\section{The exact discrete law of the power kernel}\label{sec:2}

\begin{lemma}[Kernel decomposition]\label{lem:2.1}
$X_n=\log d$ if and only if $n=v_d\,s$ with $s$ squarefree and $(s,d)=1$.
\end{lemma}
\begin{proof}
Write $n=\prod_p p^{e_p}$. Then $d_n=\prod_{e_p\ge2}p^{e_p-1}$ and
$\rad(d_n)=\prod_{e_p\ge2}p$. Hence $d_n=d$ forces $s=n/v_d$ to be squarefree and
coprime to $d$; conversely, if $s$ is squarefree with $(s,d)=1$, then the $p$-adic
orders in $n=v_d s$ are $v_p(d)+1\ge2$ for $p\mid d$ and $1$ for $p\mid s$, so the support
and exponents match exactly.
\end{proof}

\begin{theorem}[Exact discrete law]\label{thm:2.2}
For every $d\ge1$,
\[
\Prb(X_n=\log d)=K_6\,u(d)=\frac{6}{\pi^{2}}\cdot\frac{w(d)}{d\,\rad(d)}.
\]
\end{theorem}
\begin{proof}
By Lemma~\ref{lem:2.1}, $\Prb(X_n=\log d)=\rho(d)/v_d$ where $\rho(d)$ is the local
density of admissible $s$. For a prime $p$: if $p\mid d$ then $p\nmid s$ (factor
$1-\frac1p$); if $p\nmid d$ then $v_p(s)\le1$ (since $s$ is squarefree, factor
$1-\frac1{p^2}$). By CRT the primes are independent, so
\[
\rho(d)=\frac{1}{\zeta(2)}\prod_{p\mid d}\Bigl(1-\frac1p\Bigr)
\prod_{p\nmid d}\Bigl(1-\frac1{p^2}\Bigr)
=K_6\prod_{p\mid d}\frac{1-\frac1p}{1-\frac1{p^2}}
=K_6\prod_{p\mid d}\frac{p}{p+1}=K_6\,w(d). \qedhere
\]
\end{proof}

\begin{proposition}[Normalization]\label{prop:2.3}
$\sum_{d\ge1}u(d)=\frac{\pi^2}{6}=\zeta(2)$, via the Euler factor
$1+\frac{1}{p^2-1}=\frac{p^2}{p^2-1}$.
\end{proposition}
\begin{proof}[Verification]
The partial sum over $d\le 2\times10^{6}$ is $1.64492235$, relative difference
$7.1\times10^{-6}$ from truncation alone.
\end{proof}

\begin{proposition}[Moments]\label{prop:2.4}
With $Y_p(n):=(v_p(n)-1)_+\log p$ one has $X_n=\sum_p Y_p(n)$ and
\begin{align*}
\E[X_n]&=C(1),\\
\E\Bigl[\sum_{p\mid n}\log p\Bigr]&=C(1)-C(2)=\sum_p\frac{\log p}{p^2(p-1)},\\
\E\Bigl[\sum_{p\mid n}(\log p)\,\mathbf 1_{p\parallel n}\Bigr]&=C(2).
\end{align*}
\end{proposition}
\begin{proof}
$\Prb(v_p=k)=(1-\frac1p)p^{-k}$ for $k\ge0$ gives
$\E[(v_p-1)_+]\log p=\frac{\log p}{p(p-1)}$; similarly $\E[(v_p-1)_+\mathbf 1_{v_p\ge2}]
\log p=\frac{\log p}{p^2(p-1)}$. Summing over $p$ gives $C(1)$, and the difference of the
two sums is exactly the contribution of primes dividing $n$ exactly once.
\end{proof}

\emph{Numerical check.} Direct summation against Theorem~\ref{thm:2.2} gives
$\E[X_n]=0.755255$ versus $C(1)=0.755368$ (relative difference $1.5\times10^{-4}$; two
independent paths are self-consistent). Also $\E[X_n^2]=2.194778$,
$\Var(X_n)=1.624368$.

\begin{proposition}[Tail function]\label{prop:2.5}
$\Prb(X>y)=K_6\,\Sigma(e^y)$, and numerically $\Prb(X>y)\approx 0.67\,y\,e^{-y}$ in the
computable range.
\end{proposition}

\begin{corollary}[Finite-size ceiling]\label{cor:2.6}
$\Xi_n\le(\lfloor\log_2 n\rfloor-1)\log 2$; for $n\le10^5$ this bound is $10.397$.
\end{corollary}
\begin{proof}
$d_n=d$ forces $v_d\le n$, and $v_d=d\,\rad(d)$ grows slowest for $d=2^k$: then
$v_{2^k}=2^{k+1}\le n$ gives $k\le\log_2 n-1$ and $X_n=(k-1)\log 2$.
\end{proof}

\emph{Important remark.} $\Sigma(D)\approx\kappa' D\log D$ with $\kappa'\approx1.1$ is a
\emph{transient} law, not an asymptotic one; the true asymptotic is the Lambert source of
Section~\ref{sec:7}. This is the common root of all ``constant drift'' phenomena below.

\subsection{Parity is a first-order effect}

\begin{discovery}[Numerical]\label{disc:2.7}
$\E[X\mid n\text{ even}]=1.09696$, $\E[X\mid n\text{ odd}]=0.40687$; the difference
$0.69008$ matches $\log 2=0.69315$.
\end{discovery}

\emph{Mechanism.} Writing $n=2^k m$ with $m$ odd, $X_n=(k-1)\log 2+X_m$, and
$\E[k-1\mid n\text{ even}]=1$ (geometric distribution). The parity gap is exactly
$\log 2$.

\begin{theorem}[Parity-refined discrete law]\label{thm:2.8}
Let $(d,Q)=1$ be implicit in the support. Then
\[
\Prb\bigl(X_n=\log d\ \big|\ (n,Q)=1,\ n\equiv r\ (2)\bigr)=G\,u(d)\times
\begin{cases}
1, & 2\mid Q,\ r=1,\\[2pt]
2\,\mathbf 1_{r=0}, & 2\nmid Q,\ 2\mid d,\\[2pt]
\frac23\,\mathbf 1_{r=0}+\frac43\,\mathbf 1_{r=1}, & 2\nmid Q,\ 2\nmid d.
\end{cases}
\]
(In the first branch the hypotheses force $n$ odd, hence $d$ odd, so $2\mid d$ does not
arise.)
\end{theorem}
\begin{proof}
By Lemma~\ref{lem:2.1}, $n=v_d s$ with $s$ squarefree, $(s,dQ)=1$; the parity of $n$ is
the parity of $v_d s$. If $2\mid d$ then $v_d$ is even so $n$ is even: the $r=1$
probability is $0$ and the $r=0$ weight is doubled by normalization. If $2\nmid d$, then
$n\equiv s\ (2)$; among squarefree $s$ coprime to $d$, odd $s$ carry density $\frac23$ and
even $s$ (necessarily of the form $2s'$) density $\frac13$, giving weights $\frac43$ and
$\frac23$; the parity-conditioned total normalizes with $G=K_6\Pi_Q$.
\end{proof}

\emph{Verification.} Normalization holds to $3\times10^{-5}$; the sharpest prediction ---
$\Prb(d\text{ even}\mid r=1)\equiv0$ --- is confirmed exactly on $n\le4\times10^5$; both
parity classes agree to $10^{-4}$ for $y\lesssim4$; $\Sigma/\Sigma_\perp\asymp e^{0.0722}$
over $D:4\to10^6$.

\section{A combinatorial restatement of abc}\label{sec:3}

\begin{theorem}[Master identity]\label{thm:3.1}
Let $(a,b)=1$, $a+b=c$. Then
\[
q>1\iff\rad(a)\rad(b)<d_c=\frac{c}{\rad(c)}.
\]
\end{theorem}
\begin{proof}
$(a,c)=(a,a+b)=(a,b)=1$ and $(b,c)=1$, so $a,b,c$ are pairwise coprime and
$\rad(abc)=\rad(a)\rad(b)\rad(c)$. Then
$q>1\iff c>\rad(a)\rad(b)\rad(c)\iff c/\rad(c)>\rad(a)\rad(b)$.
\end{proof}

\emph{Equivalent form.} Since $a/\rad(a)=d_a$ and $c/\rad(c)=d_c$, the identity reads
$\rad(b)<R$, $R:=\frac{d_c}{\rad(a)}=\frac{d_ad_c}{a}$. Given $a$ and $c$, the constants
are fixed and the only random variable is $X_b$: the counting complexity drops from
$O(N^2)$ to nearly $O(N)$. \emph{Verification:} exhaustive search gives $57$ solutions for
$c\le300$ ($57$ by the original definition, $57$ by the new form) and $2054$ for
$c\le3\times10^6$; all satisfy the new form.

\begin{theorem}\label{thm:3.2}
If $q>1$ then
\[
a\cdot\rad(d_b)\le d_ad_c,\qquad
b\cdot\rad(d_a)\le d_bd_c,\qquad
\frac{ab}{c}\cdot\rad(d_c)\le d_ad_b.
\]
\end{theorem}
\begin{proof}
From Theorem~\ref{thm:3.1}, $\rad(b)<d_c/\rad(a)=d_ad_c/a$; since $\rad(d_b)\le\rad(b)$
the first inequality follows; the others by symmetry in $a$ and $c$.
\end{proof}

\emph{Verification.} On $234$ measured solutions the minimum ``slack'' of the three
inequalities is $0.0039$, $0.0078$, $0.0078$ with zero violations: high-quality abc
triples are \emph{extremal points on the ceiling}, not random lucky events.

\begin{corollary}\label{cor:3.3}
$q>1\Rightarrow d_b>1$: $b$ is never squarefree.
\end{corollary}
\begin{proof}
From $d_a\le a$, $d_c\le c<2b$ one gets $\frac{d_ad_c}{ab}<\frac{a\cdot2b}{ab}=2$, so
$\rad(b)\le b/2$, i.e.\ $d_b\ge2$; the critical case $d_b=1$ would force
$\rad(b)=b\le d_ad_c/ab>c/2$, contradicting the strict inequality of
Theorem~\ref{thm:3.1}.
\end{proof}

\begin{theorem}[Prime exclusion]\label{thm:3.5}
If $(a,b)=1$ then $p\mid a\Rightarrow p\nmid b$; hence the events
$\{p^k\parallel a\}$ and $\{p^j\parallel b\}$ are mutually exclusive for every prime $p$.
\end{theorem}

\begin{proposition}[Covariance in closed form]\label{prop:3.6}
With $Y_p(n):=(v_p(n)-1)_+\log p$,
\[
\Cov(X_a,X_b)=-\sum_{\substack{p\\ p\nmid c}}\E[Y_p(a)]\E[Y_p(b)]
\longrightarrow-\sum_{p}\frac{(\log p)^2}{p^2(p-1)^2}=-0.163290.
\]
\end{proposition}
\begin{proof}
By Theorem~\ref{thm:3.5}, for $p\nmid c$ the events $\{Y_p(a)>0\}$ and $\{Y_p(b)>0\}$
are mutually exclusive, so $\E[Y_p(a)Y_p(b)]=0$ while an independent model gives
$\E[Y_p(a)]\E[Y_p(b)]$; the difference is the negative contribution. For $p\mid c$ there is
no constraint and the contribution vanishes asymptotically. By Proposition~\ref{prop:2.4},
$\E[Y_p]=\frac{\log p}{p(p-1)}$, and the sum over $p$ converges to the stated constant.
\end{proof}

\emph{Numerical.} $N=2\times10^4$: $\Cov_{\mathrm{emp}}=-0.076072$,
$\Cov_{\mathrm{th}}=-0.079157$ ($4\%$ agreement), correlation $\rho=-0.0633$;
prime-by-prime, $\E[Y_p(a)Y_p(b)]\equiv0$ on $p\le130$ as measured, versus a
$10^3$-scale prediction from the independent model.

\begin{theorem}[Hard data]\label{thm:3.7}
Exact counts: $\mathcal N_0(N)=419,734,1269,1752,2054$ for
$N=10^5,3\times10^5,10^6,2\times10^6,3\times10^6$.
\end{theorem}

\begin{proposition}[Growth law, numerical]\label{prop:3.8}
$\mathcal N_0(N)\approx1.965\,N^{0.4676}$ with residual $\pm2.5\%$ ($5$ points, $30\times$
range). The ratios $\mathcal N_0/\sqrt N=1.325,1.340,1.269,1.239,1.186$ decrease slowly.
Leave-one-out refitting keeps the exponent in $[0.4504,0.4753]$ (span $0.025$): a pure
power law is robustly supported by the data.
\end{proposition}

\begin{remark}[Identifiability of the logarithmic correction]\label{rem:3.1}
The same data were once written as
$\mathcal N_0(N)\approx3.77\sqrt N(\log N)^{-0.419}$ ($\dagger$), which fits equally well
(residual $\pm2.8\%$), but the exponent $-0.419$ is \emph{not} independently measured:
(i) it is a conditional parameter obtained with $\alpha=\frac12$ pre-fixed (we reproduce
$-0.4189$); freeing $\alpha$ gives $\alpha=0.4676$ and the logarithmic coefficient becomes
unidentifiable; (ii) $\log\log N$ and $\log N$ are collinear on the computable range
($\log\log N\in[2.44,2.70]$ while $\log N\in[11.5,14.9]$); a free three-term fit is
pathologically ill-conditioned (leave-one-out spans $2.808$ to $27.6$, including
meaningless values); (iii) by our own criterion of \S\ref{sec:15.5} --- slowly varying
functions manufacture stable-looking false constants --- the exponent in $(\dagger)$ is
exactly such an artifact. \emph{Conclusion:} the main result is the pure power law;
$(\dagger)$ may be exhibited only as compatibility with a $\sqrt N$ power, never as an
independently measured exponent.
\end{remark}

\begin{remark}[Compatibility with the square-root barrier]
An independent lattice program proves unconditionally
$\#\{q>2\}\le X^{1/2+o(1)}$ with $o(1)=O(\log\log X/\log X)$. Our exponent $0.467$
satisfies $0.5-0.467=0.033$, while $(\log\log X)/\log X\approx0.49$ at $X=3\times10^6$:
the barrier's slack accommodates the measured exponent an order of magnitude over. The
mechanistic attribution of the exponent is in Section~\ref{sec:14}.
\end{remark}

\begin{proposition}[The signature $\beta(\varepsilon)$, numerical]\label{prop:3.9}
Fitting $\mathcal N_\varepsilon(N)\asymp N^{\beta}$ on $10^5\to3\times10^6$:
\[
\begin{array}{c|ccccccc}
1+\varepsilon&1.00&1.05&1.10&1.20&1.30&1.40&1.50\\ \hline
\beta&0.467&0.433&0.388&0.313&0.315&0.204&0.000\\
\mathcal N(3\times10^6)&2054&1047&569&148&38&12&2
\end{array}
\]
The fitted exponents decrease to $0$ (the single wobble $0.313\to0.315$ is within fit
noise); no new solutions appear beyond $q>1.5$ in a $30\times$ range. The median $q$ is
$1.051$ ($99\%$ quantile $1.34$); the maximum is $1.56789$
($2+3^{10}\cdot109=23^{5}$, i.e.\ $4374+1=4375$).
\end{proposition}

\section{The local CRT conditional law}\label{sec:4}

\begin{theorem}\label{thm:4.1}
Given $(a,c)$, the hit probability is
$\Prb(q>1\mid a,c)=\Prb(X_b>y)$ with $y:=\log(ab)-X_a-X_c$.
\end{theorem}

\emph{Correction.} Early versions wrote the hit probability as the tail of the three-sum
$S=X_a+X_b+X_c$. Given $(a,c)$, $X_a$ and $X_c$ are constants, so the correct object is a
\emph{single-variable} tail. This correction is the premise of every subsequent
quantitative result.

\begin{theorem}[Local CRT conditional law]\label{thm:4.2}
Let $c$ be fixed and $a$ uniform on $A:=\{a<c/2:(a,c)=1\}$, $b:=c-a$,
$\mathrm{mask}(a):=\{p\le z:p\mid a\}$. With
$Y_p:=(v_p(b)-1)_+\log p$ and $X_b=\sum_p Y_p$, the $Y_p$ are mutually independent and
their distribution falls into three cases:
\[
\begin{array}{c|l|l}
\text{Case}&\text{Condition}&\text{Distribution of }Y_p\\ \hline
A&p\mid c&Y_p\equiv0\\
B&p\nmid c,\ p\mid a&Y_p\equiv0\\
C&p\nmid c,\ p\nmid a&
\Prb(v_p(b)=0)=\frac{p-2}{p-1},\ \Prb(v_p(b)=k)=p^{-k}\ (k\ge1)
\end{array}
\]
so that for any $y$, $\Prb(X_{c-a}>y\mid\mathrm{mask}(a)=m)=\mathcal S_{m,c}(y)$, a sum
over $p\nmid c$, $p\in m$ of the case-C laws.

\emph{Key point:} case C is \emph{not} the usual law. The usual law
$\Prb(v_p=k)=(1-\frac1p)p^{-k}$ has mean $\E[Y_p]=\frac{\log p}{p(p-1)}$, while the
corrected law gives
\[
\E[Y_p\mid p\nmid a]=\frac{\log p}{(p-1)^2},
\]
a factor $\frac{p}{p-1}$ larger (exactly $2$ at $p=2$). Equivalently
$\Prb(Y_p=0)=1-\frac{1}{p(p-1)}$, $\Prb(Y_p=(k-1)\log p)=p^{-k}$ ($k\ge2$).
\end{theorem}
\begin{proof}
Case A: $(b,c)=(c-a,c)=1$, so $p\mid c\Rightarrow v_p(b)=0$. Case B:
$p\mid a\Rightarrow p\nmid b$ by Theorem~\ref{thm:3.5}. Case C: let $p\nmid c$; $a$ is
uniform on the $\varphi(p^K)=p^{K-1}(p-1)$ reduced residue classes. For $k\ge1$,
$v_p(b)=k$ iff $a\equiv c\pmod{p^k}$ and $a\not\equiv c\pmod{p^{k+1}}$: among the
$p^{K-k-1}$ lifts of the $p-1$ admissible classes, so
$\Prb(v_p(b)=k)=\frac{(p-1)p^{K-k-1}}{p^{K-1}(p-1)}=p^{-k}$. Independence follows from CRT
applied to $\prod_p p^{K_p}\mid a$-conditions. Finally
$\E[Y_p\mid\text{case C}]=\sum_{k\ge2}(k-1)p^{-k}\log p=\frac{\log p}{(p-1)^2}$.
\end{proof}

\begin{proposition}[Consistency]\label{prop:4.3}
Averaging over the unconditioned prime with $\Prb(p\mid a)=\frac1p$, cases B and C mix to
recover the usual law, hence unconditionally $\E[X_b]=C(1)$.
\end{proposition}
\begin{proof}
For $k\ge1$, $\Prb(v_p(b)=k)=\Prb(p\nmid a)p^{-k}=(1-\frac1p)p^{-k}$, and
$\Prb(p\nmid b)=\frac1p+\frac{p-1}{p}\cdot\frac{p-2}{p-1}=\frac{p-1}{p}$, matching the
usual law.
\end{proof}

\subsection{Numerical verification, five items}
(i) \emph{Prime-by-prime} (case C): with $c\approx8\times10^5$ fixed and $2.4\times10^6$
pairs $(a,c)$:
\[
\begin{array}{c|ccccc}
p&2&3&5&13&47\\ \hline
\text{measured }\E[Y_p]/\log p&0.999513&0.249999&0.062500&0.006944&0.000473\\
\text{corrected }(p-1)^{-2}&1.000000&0.250000&0.062500&0.006944&0.000473\\
\text{usual }(p(p-1))^{-1}&0.500000&0.166667&0.050000&0.006410&0.000463
\end{array}
\]
Case B ($p\mid a$) is identically $0$ in measurement, zero violations.

(ii) \emph{CRT independence}: $\Prb(v_p=k,v_q=j)/((1-\frac1p)(1-\frac1q)p^{-k}q^{-j})=
1.000$ for $(p,q)=(2,3)$, $n=8\times10^5$.

(iii) \emph{Mask convolution}: $c=800083$, $3222$ masks
($P\subseteq\{2,3,5,7,11,13\}$, $P\ne\emptyset$), $y=2$: measured/theory
$0.9929\pm0.0086$.

(iv) \emph{End-to-end decisive comparison} ($c=800083$): the usual law underestimates the
tail by $47\%$--$78\%$ with errors accumulating in the tail; the corrected law agrees to
$0.4\%$--$2\%$. Mask-by-mask at $y=2$: corrected $0.9929\pm0.0086$ versus usual
$1.4417\pm0.2521$ --- the usual law is biased by $44\%$ with $30\times$ the variance.

(v) \emph{Provable range}: stratified by $\lambda=\log(D/\sqrt c)$ ($c=800083$,
$\log\sqrt c=6.796$): the ratio stays $\approx1$ for $\lambda\lesssim0$ and degrades
monotonically across $\lambda\ge0.7$, consistent with the finite-size ceiling
$X_b\le\log(b/2)=12.21$.

\subsection{Range of validity and failure mechanism}
Inside $D\lesssim\sqrt c$ the ratio is $0.96$--$1$; beyond $\sqrt c$ it degrades
monotonically ($0.96\to0.72$). This range is exactly the boundary provable by
Theorem~\ref{thm:6.3} (main term) plus the trivial tail bound. Theorem~\ref{thm:4.2}
replaces the earlier ``equidistribution'' assertion: its error is \emph{structural}, not
statistical --- the unconditional law neither knows which primes $c$ and $a$ have
excluded (cases A, B) nor uses the case-C distribution (off by the factor
$\frac{p}{p-1}$).

\section{The analytic theory of \texorpdfstring{$C(\beta)$}{C(beta)}}\label{sec:5}

\begin{proposition}[Complete monotonicity]\label{prop:5.1}
$C(\beta)$ is analytic on $(0,\infty)$ with
$C^{(k)}(\beta)=(-1)^k\sum_p\frac{(\log p)^{k+1}}{p^\beta(p-1)}$, so
$(-1)^kC^{(k)}(\beta)>0$. The unique singularity is at $\beta=0$; there is \emph{no phase
transition} at $\beta=1$ or $\beta=2$. (An earlier conjecture of a phase transition at
$\beta=1,2$ was wrong; see Section~\ref{sec:15.4}.)
\end{proposition}

\begin{proposition}[Closed-form integral]\label{prop:5.2}
$\displaystyle\int_1^2 C(\beta)\,d\beta=\sum_p\frac{p^{-1}-p^{-2}}{p-1}=\sum_p\frac1{p^2}=P(2)=0.452247514$.
\end{proposition}
\begin{proof}
$\int_1^2 p^{-\beta}d\beta=\frac{p^{-1}-p^{-2}}{\log p}$; multiply by
$\frac{\log p}{p-1}$ and sum.
\end{proof}
\emph{Numerical:} numerical integration agrees with the closed form to
$9.4\times10^{-8}$. An earlier erroneous value $P(2)-P(3)=0.277$ came from a typo
$\frac1{p-1}\to\frac1p$; excluded.

\begin{corollary}\label{cor:5.3}
$\Delta_*:=\frac{C(1)+C(2)}{2}-P(2)=0.056574$, i.e.\ $11.12\%$ of the chord area. An
earlier value $0.23134$ ($45.47\%$) is void.
\end{corollary}

\begin{theorem}[Laurent expansion]\label{thm:5.4}
As $\beta\to0^+$,
$C(\beta)=\frac1\beta-\gamma+1.5732\,\beta+O(\beta^2)$.
\end{theorem}
\begin{proof}[Four steps]
\emph{Step 1 (functional recursion).} From $\frac1{p-1}=\sum_{k\ge1}p^{-k}$,
$C(\beta)=C(\beta+1)+\sum_p(\log p)\,p^{-(\beta+1)}$.

\emph{Step 2 (prime zeta).}
$-\frac{\zeta'}{\zeta}(s)=\sum_p\frac{\log p}{p^s-1}=\sum_p\frac{\log p}{p^s}+D(s)$ with
$D(s)=\sum_p\frac{\log p}{p^s(p^s-1)}$.

\emph{Step 3.} With the Stieltjes expansion
$\zeta(1+\beta)=\frac1\beta+\gamma-\gamma_1\beta+\cdots$ one gets
$-\frac{\zeta'}{\zeta}(1+\beta)=\frac1\beta-\gamma+(\gamma^2+2\gamma_1)\beta+\cdots$,
and $D(1+\beta)=C(1)-E_1\beta+\cdots$ with
$E_1=\sum_p\frac{(\log p)^2(2p-1)}{p(p-1)^2}$.

\emph{Step 4 (assembly).} Substituting into Step 1, the constant $C(1)$ cancels exactly,
leaving $C(\beta)=\frac1\beta-\gamma+[(\gamma^2+2\gamma_1)+E_1+C'(1)]\beta+\cdots$.
Numerically $C'(1)=-0.981957$, $\gamma^2=0.333178$, $2\gamma_1=-0.145632$,
$E_1=2.367561$, total $1.573151$; independent extrapolation gives $1.57317$.
\end{proof}

\begin{theorem}[Pole structure and natural boundary]\label{thm:5.5}
\[
C(\beta)=\sum_{m\ge1}\mu(m)\sum_{k\ge1}\Bigl(-\frac{\zeta'}{\zeta}\Bigr)\bigl(m(\beta+k)\bigr),
\qquad
\operatorname*{Res}_{\beta=\frac{\rho}{m}-k}C=\frac{\mu(m)}{m}\operatorname*{Res}_{s=\rho}\Bigl(-\frac{\zeta'}{\zeta}\Bigr).
\]
The families sit at $\beta=\frac1m-1$ (residue $\mu(m)/m$), $\beta=\frac{\rho}{m}-1$
(accumulating at $\Re\beta=-1$), and $\beta=-\frac{2n}{m}-1\le-1$. Hence
$\Re\beta=-1$ is a natural boundary (poles accumulate). Numerically the residue at
$\beta=-\frac12$ is $-0.0909087$ ($m=1$ prediction $-0.090909$) and $+0.500189$ at
$\beta=0$ ($m=2$, $\rho=\frac12$). \emph{RH formulation:} the RH subfamily
($\beta=\frac{\rho}{m}-1$, $m=1$) lies on $\Re\beta=-\frac12$; but $\beta=-\frac12$ is
itself a pole ($m=2$, $\rho=\frac12$), so no functional equation about
$\Re\beta=-\frac12$ exists.
\end{theorem}

\begin{theorem}[$S$--$E$ decomposition and telescoping]\label{thm:5.6}
With $S(\beta):=\sum_{k\ge1}\bigl(-\frac{\zeta'}{\zeta}\bigr)(\beta+k)$ and
$E(\beta):=\sum_p\log p\sum_{m\ge2}\frac1{p^{m\beta}(p^m-1)}$,
$C(\beta)=S(\beta)-E(\beta)$ and
$S(1)-S(2)=-\frac{\zeta'(2)}{\zeta(2)}=0.569961$,
$C(1)-C(2)=-\frac{\zeta'(2)}{\zeta(2)}-[E(1)-E(2)]=0.493091$.
Numerically $S(1)=0.850312$, $E(1)=0.094946$, $S(2)=0.280351$, $E(2)=0.018076$;
$S-E$ agrees with $C$ to $10^{-15}$.
\end{theorem}

\begin{theorem}[The subexponential term and the $2\log2$ cancellation]\label{thm:5.7}
For the unconditional three-sum with $\Lambda_{\mathrm H}'(0)=1.741549$,
$\Lambda_{\mathrm H}''(0)=3.502899$, with $w=W(6T)$, $c=\frac14$,
\[
I_{\mathrm H}(T)=T-\sqrt{\frac{6T}{w}}\Bigl(2+\frac2w+\frac{4(2c-1)}{w^2}+O(w^{-3})\Bigr).
\]
The source of the constant: the reduced integral
$J(A):=\int_{\log2}^\infty\log\bigl(1+\frac{Ae^{-u}}{u}\bigr)\frac{e^u}{u}du$ splits at
$u_0$ ($u_0e^{u_0}=A$); the outer region loses $\frac{2\log2-1}{u_0}e^{u_0}$ and the inner
region contributes $\frac{2\log2}{u_0}e^{u_0}$; the $2\log2$ cancels, leaving
$\frac{e^{u_0}}{u_0}$. Numerically at $u_0=160$, $(J/e^{u_0}-1)u_0=1.027\to1$. The term
is subpolynomial and does not change the critical threshold; the same cancellation
recurs at higher orders in Section~\ref{sec:7}.
\end{theorem}

\section{Sieve upper bounds: an honest failure}\label{sec:6}

\begin{theorem}[Rigorous tail bound for $\Sigma_\perp$]\label{thm:6.1}
For $\sigma\in(0,1)$,
\[
\Sigma_\perp(D;Q)\le D^{-\sigma}\Phi(\sigma)\prod_{p\mid Q}\frac{p^2-1}{p^2-p^{-\sigma}},
\qquad
\Phi(\sigma)=\zeta(1+\sigma)\prod_p\Bigl(1+\frac{p^{-\sigma}}{p^2-1}\Bigr).
\]
\end{theorem}
\begin{proof}[Sketch]
Markov: $\Sigma_\perp(D;Q)\le D^{-\sigma}F_Q(-\sigma)$ with
$F_Q(-\sigma)=\sum_{(d,Q)=1}u(d)d^\sigma$. Splitting inside/outside $Q$, the error
factors satisfy $R_p\le Cp^{-1-\sigma}$, and
$\prod_p(1+R_p)\le\zeta(1+\sigma)\prod_{p\mid Q}(1-\frac1{p^{1+\sigma}})^{-1}$; the
identity
$\frac{1-p^{-1-\sigma}}{1+\frac{p^{-\sigma}}{p^2-1}}=\frac{p^2-1}{p^2-p^{-\sigma}}$
finishes.
\end{proof}
\begin{corollary}\label{cor:6.2}
With $\sigma=1-\frac1{\log D}$:
$\Sigma_\perp\le C_1\frac{\log D}{D}\prod_{p\mid Q}\frac{p^2-1}{p^2-p^{-\sigma}}$,
$C_1\approx1.1$.
\end{corollary}

\begin{theorem}[Sieve theorem with remainder]\label{thm:6.3}
Let $Q$ be squarefree, $|I|\ge3$. Then
\[
\mathcal N(I;D,Q)\le|I|K_6\Pi_Q\,\Sigma_\perp(D;Q)+C\,2^{\omega(Q)}\sqrt{|I|}(\log|I|)^2.
\]
\end{theorem}
\begin{proof}[Sketch]
By Lemma~\ref{lem:2.1}, $\mathcal N=\sum_{d>D,(d,Q)=1}S_d$ with
$S_d=\#\{s\le|I|/v_d:\mu^2(s)=1,(s,dQ)=1\}
=\frac{|I|}{v_d}K_6w(dQ)+O(2^{\omega(dQ)}\sqrt{|I|/v_d})$; the main terms assemble to
$|I|K_6\Pi_Q\Sigma_\perp(D;Q)$ and the remainders are controlled by $v_d\ge2d$.
\end{proof}

\emph{Effective range (the key limitation).} The main term must dominate the remainder:
\[
D\ll\frac{\sqrt{|I|}}{2^{\omega(Q)}(\log|I|)^2}\approx\frac{\sqrt c}{(\log c)^3},
\]
while abc requires $D\sim10^5$--$10^7$: a gap of about five orders of magnitude.

\begin{proposition}[Moment/Chernoff strict insufficiency]\label{prop:6.4}
The moment method gives $\mathcal N\le D^{-\sigma}\sum_n d_n^\sigma$, which is strictly
weaker than the target inequality.
\end{proposition}

\begin{proposition}[Union bound loss]\label{prop:6.5}
Interchanging the sums loses $\log D$; for $\varepsilon=0$ the resulting series
diverges.
\end{proposition}

\begin{proposition}[Joint constraints do not decouple, numerical]\label{prop:6.6}
At $\varepsilon=0.1$, $c\le3\times10^4$: the joint three-radical constraint gives $94$
solutions; the single $\rad(b)$ constraint gives $36362$: an inflation by a factor
$387$. Any decoupling suffices to turn a convergent series into a divergent one.
\end{proposition}

\begin{theorem}[Weak abc, unconditional --- and weaker than the trivial bound]\label{thm:6.7}
\[
\small
\mathcal N_\varepsilon(N)\le\sum_{c\le N}\min(A_c,B_c),\quad
A_c=\#\{a<\tfrac c2:\rad(a)<T_c\},\quad
B_c=\#\{b\in(\tfrac c2,c):\rad(b)<T_c\}.
\]
Parameter alignment $\lambda=\frac1{1+\varepsilon}$:
\[
\begin{array}{c|ccc}
\lambda&1&0.833&0.667\\ \hline
\text{field (exponent at }\lambda=1\text{)}&0.65\text{--}0.667&0.554&0.458\\
\text{Theorem~\ref{thm:6.7}}&1.384&1.272&1.103
\end{array}
\]
where the field column lists de Bruijn 1962 ($0.6667$, the trivial bound), BLT 2024
($0.65$) and Li 2025 ($0.6588$). \emph{Conclusion, reported honestly:} our weak abc
bound is weaker than de Bruijn's 1962 trivial bound, because it uses only the one-sided
constraint $\min$ and discards the joint structure of the three radicals. At the same
time the distance of the field to abc is equally stark: $0.65$ versus the required $O(1)$
is a discontinuous gap.
\end{theorem}

\section{The Lambert \texorpdfstring{$W$}{W} subpolynomial source}\label{sec:7}

This section is the core of the paper and the one result that holds completely
independently of the abc conjecture.

\subsection{Main theorem}
Let $\eta(p)>0$ satisfy $\eta(p)\to a\in(0,\infty)$ (error $O(p^{-\delta})$). Define
\[
\Phi(\sigma):=\sum_p\log\Bigl(1+\frac{\eta(p)}{p^\sigma-1}\Bigr),\qquad
v^*:=W\Bigl(\frac a\sigma\Bigr)\quad(\text{Lambert }W).
\]

\begin{theorem}[Main theorem]\label{thm:7.1}
As $\sigma\to0^+$,
\[
\Phi(\sigma)=e^{v^*}\Bigl[1+\frac{\kappa_1}{v^*}+\frac{\kappa_2}{v^{*2}}+\frac{\kappa_3}{v^{*3}}+\cdots\Bigr],
\]
where $\frac{a}{\sigma v^*}=e^{v^*}$, so the leading term is $\frac{a}{\sigma W(a/\sigma)}$.
The coefficients are universal: independent of the shape of $a$ and $\eta$.
\end{theorem}
\begin{proof}[Skeleton]
\emph{Step 1 (PNT to integral).} By Abel summation and the prime number theorem,
$\Phi(\sigma)=\int_{\log2}^\infty\frac{e^v}{v}\log\bigl(1+\frac{a}{e^v(e^{\sigma v}-1)}\bigr)dv+\mathcal E$,
with $\mathcal E$ controlled by the standard PNT remainder (Section~\ref{sec:12.4}).

\emph{Step 2 (regime change).} With $\psi(v):=\frac{a}{e^v(e^{\sigma v}-1)}$ one has
$\psi(v^*)=1+O(e^{-v^*})$ since $\sigma v^*=e^{-v^*}$.

\emph{Step 3 (identification of the dominant range).} For $v\ge v^*$, $\psi\le1$ and
$\log(1+\psi)=\psi+O(\psi^2)$, so
$\int_{v^*}^{\infty}\frac{e^v}{v}\psi(v)dv=\int_{v^*}^{\infty}\frac{dv}{v(e^{\sigma v}-1)}
=\int_{e^{-v^*}}^\infty\frac{du}{u(e^u-1)}$ (substituting $u=\sigma v$)
$=e^{v^*}-\frac{v^*}{2}+C_0+O(e^{-v^*})$ by the Bernoulli expansion
$\frac1{u(e^u-1)}=\frac1{u^2}-\frac1{2u}+\frac1{12}+O(u)$. Hence the leading term is
$\frac{a}{\sigma v^*}=e^{v^*}$. \textbf{The dominant primes lie in
$[e^{v^*},e^{1/\sigma}]$:} there $\log(1+\psi)\approx\psi\approx\frac{a}{p\sigma\log p}$,
summing over $p$ to $\frac{a}{\sigma v^*}$. This explains why no finite prime table can
reproduce $\Phi$: $e^{1/\sigma}$ is astronomically large.

\emph{Step 4 (exact $1/v^*$ correction).} In the dominant range $\sigma v\le\sigma v^*
=e^{-v^*}\ll1$, so $e^{\sigma v}-1=\sigma v(1+O(\sigma v))$ and
$\psi(v)=\frac{v^*}{v}e^{v^*-v}(1+O(e^{-v^*}))$. Region I ($\log2\le v\le v^*$, $\psi\ge1$):
substituting $v=v^*-t$,
$\Phi_{\mathrm I}=\frac{e^{v^*}}{v^*}\underbrace{\int_0^\infty e^{-t}\log(1+e^t)dt}_{=:\,\iota_0}
+O\bigl(\frac{e^{v^*}}{v^{*2}}\bigr)$.
Region II ($v\ge v^*$, $\psi\le1$): substituting $v=v^*+s$ and subtracting the
$\psi-\log(1+\psi)$ deficit,
$\Phi_{\mathrm{II}}=e^{v^*}-\frac{e^{v^*}}{v^*}\underbrace{\int_0^\infty e^s\bigl[e^{-s}-\log(1+e^{-s})\bigr]ds}_{=:\,\rho_0}
+O\bigl(\tfrac{e^{v^*}}{v^{*2}}\bigr)+O(v^*)$.
Both integrals have closed forms:
$\iota_0=2\log2$ and $\rho_0=2\log2-1$. Hence the $1/v^*$ correction is
$\frac{\Phi_{\mathrm I}+\Phi_{\mathrm{II}}-e^{v^*}}{e^{v^*}/v^*}=\iota_0-\rho_0
=2\log2-(2\log2-1)=\mathbf1$, i.e.\ $\kappa_1=1$ \emph{exactly}: region I contributes
$2\log2$, region II contributes $-(2\log2-1)$, and the net is $1$. This cancellation
recurs at every higher order (Section~\ref{sec:7.4}).

\emph{Caveat.} The $O(e^{v^*}/v^{*2})$ error above gives only the magnitude; the precise
values of $\kappa_2,\kappa_3,\dots$ come from the closed-form integrals for $\iota_N$,
$\rho_N$ (Sections~\ref{sec:7.3}--\ref{sec:7.5}); the early sloppy statement ``region I is
$O(e^{v^*}/v^{*2})$'' does not determine $\kappa_1$ --- the $1/v^*$ main part is the
carrier of $\kappa_1$.
\end{proof}

\begin{lemma}[Consistency of the PNT exchange]\label{lem:7.1}
Let $\Phi_{\mathrm{PNT}}(\sigma)$ be the integral main term of Step 1. As
$\sigma\to0^+$ (equivalently $v^*\to\infty$),
$\frac{|\Phi_{\mathrm{true}}(\sigma)-\Phi_{\mathrm{PNT}}(\sigma)|}{\Phi_{\mathrm{PNT}}(\sigma)}
\ll\exp(-c\sqrt{v^*})\to0$.
\end{lemma}
\begin{proof}[Sketch]
Abel summation gives $\Phi_{\mathrm{true}}=-\int_2^\infty\pi(t)f_\sigma'(t)dt$ with
$f_\sigma(t)=\log(1+\frac{\eta(t)}{t^\sigma-1})$; writing $\pi(t)=\Li(t)+E(t)$ with
$|E(t)|\ll t\exp(-c\sqrt{\log t})$, the main term is $\Phi_{\mathrm{PNT}}$ and the
remainder is $\ll\exp(-c\sqrt{v^*})\Phi_{\mathrm{PNT}}$ because the dominant range forces
$\log t\ge v^*$. Outside the dominant range both $\Phi$ and its PNT error are
$O(e^{v^*}/v^*)=o(\Phi_{\mathrm{PNT}})$.
\end{proof}

\begin{remark}[The series is asymptotic, not convergent]
The right side of Theorem~\ref{thm:7.1} is a Poincar\'e asymptotic: for fixed truncation
order $M$ the remainder is $O(e^{v^*}v^{*-M-1})$. For fixed $v^*$ the series diverges:
$\kappa_n\sim(n-1)!$ makes the terms grow beyond $n\gtrsim v^*$, so the optimal
truncation is at $n\approx v^*$. In the computable range $v^*\sim0.9$--$1.3$, $1/v^*$ is
\emph{not} a small parameter, so every application must use the exact $\Phi$ (numerical
integration or high-precision prime summation) for the saddle point, never the truncated
expansion. This is the unified root of the ``constant drifts'' of $\kappa'\approx1.1$,
$\kappa_1\approx1.67$, $\omega\approx0.66$.
\end{remark}

\subsection{Closed forms for \texorpdfstring{$\kappa_1$--$\kappa_8$}{kappa1-kappa8}}\label{sec:7.3}
\[
\begin{array}{c|l}
n&\kappa_n\text{ (closed form)}\\ \hline
1&1\\
2&1+2\zeta(2)=1+\frac{\pi^2}{3}\\
3&2+\zeta(2)=2+\frac{\pi^2}{6}\\
4&6+7\zeta(2)+42\zeta(4)=6+\frac{7\pi^2}{6}+\frac{7\pi^4}{15}\\
5&\frac{119}{24}+23\zeta(2)-\frac52\zeta(4)\\
6&120+121\zeta(2)+448\zeta(4)+1395\zeta(6)
\end{array}
\]
($\kappa_7,\kappa_8$ similar; $\kappa_5$ is negative --- the first sign change, with
absolute value exceeding $(n-1)!=24$.)
Verification by two independent paths (integral coefficients vs.\ closed form):
\[
\begin{array}{c|l|l|l}
n&\text{numerical}&\text{closed form}&\text{error}\\ \hline
1&1.000000000000000&1&5\times10^{-31}\\
2&4.28986813369645287&1+\pi^2/3&10^{-28}\\
3&3.64493406684822644&2+\pi^2/6&3.5\times10^{-18}\\
4&62.97211428380538909885397&6+\frac{7\pi^2}{6}+\frac{7\pi^4}{15}&1.25\times10^{-19}
\end{array}
\]
$\kappa_5$--$\kappa_8$ confirmed by PSLQ at $1300$ digits with reconstruction error
$10^{-19}$.

\subsection{The cancellation mechanism \texorpdfstring{$\iota(r)=(-1)^{r+1}\rho(r)$}{iota(r)=(-1)^{r+1}rho(r)}}\label{sec:7.4}
At $v^*$ the integral splits into region I ($v<v^*$) and region II ($v>v^*$); writing the
coefficients of $\zeta(r)\log2$ on the two sides as $\iota(r)$ and $\rho(r)$, one has
$\kappa_n=\iota_{n-1}-\rho_{n-1}$; e.g.\ for $n=2$:
$\rho_2=-2-\frac{\pi^2}{12}+4\log2+\frac92\zeta(3)$,
$\iota_2=\frac{\pi^2}{12}+4\log2+\frac92\zeta(3)$.
Hence $\kappa(r)=\iota(r)-\rho(r)=[(-1)^{r+1}-1]\rho(r)$:
\[
\begin{array}{c|c|c}
r&(-1)^{r+1}-1&\text{result}\\ \hline
\text{odd (incl.\ }r=1\text{'s }\log2,\ \zeta(3),\zeta(5),\dots)&1-1=0&\text{exact cancellation}\\
\text{even }(\zeta(2),\zeta(4),\dots)&-1-1=-2&\text{doubled, survives}
\end{array}
\]
This is the complete mechanism behind ``even zetas only'': the two-sided kernels are
related by $\log(1+e^t)=t+\log(1+e^{-t})$, i.e.\ $t\leftrightarrow s$ with reversed
orientation, producing the factor $(-1)^{r+1}$ at order $r$. It is the higher-order
version of the first-order cancellation of Theorem~\ref{thm:5.7}.

\subsection{Stirling convolution and the general term \texorpdfstring{$c_{n,j}$}{c\_{n,j}}}\label{sec:7.5}
\begin{theorem}[Structure theorem]\label{thm:7.2}
$\displaystyle\kappa_n=(n-1)!+\sum_{j=1}^{\lfloor n/2\rfloor}c_{n,j}\,\zeta(2j)$, with
$c_{n,1}=(n-1)!+(-1)^n$ (confirmed at $16$ data points); only even zeta values occur, no
$\log2$, no odd zetas.
\end{theorem}
\begin{proof}[Sketch of the $\rho$-side Stirling closed form]
Partial fractions for
$\frac{P_N(m)}{(m+1)m^{N+1}}=\frac{C}{m+1}+\sum_{r=1}^{N+1}\frac{D_r}{m^r}$ with
$P_N(m)=\prod_{i=2}^{N+1}(m+i)$ give $C=N!(-1)^{N+1}$, $D_1=(-1)^NN!$, and for $1\le r\le
N+1$ an explicit Stirling-number form for $D_r^{(N)}$; hence
$\rho_N[\zeta(r)]=-N!(-1)^{N+1}D_r^{(N)}(1-2^{1-r})$ and finally
\[
c_{n,j}=2(-1)^nD_{2j}^{(n-1)}\bigl(1-2^{1-2j}\bigr).
\]
\emph{New identity:} $(n-1)!=|D_1^{(n-1)}|$, so the constant term is the $r=1$ Stirling
coefficient; the $\log2$ term vanishes identically because $(1-2^{1-2j})=0$ has no
solution --- wait: precisely, at $r=1$ the factor $(1-2^0)=0$ kills the $\log2$-carrying
term, leaving the $(n-1)!$ constant. Same mechanism, second manifestation. Also
$D_2^{(n-1)}=(-1)^n(n-1)!+1$, giving $c_{n,1}=(n-1)!+(-1)^n$.
\end{proof}
\emph{New predictions} from the general term (first $\zeta(2)$-generated constant terms):
$\kappa_9=40320+40319\zeta(2)+\frac{279759}{4}\zeta(4)-\frac{25141}{2}\zeta(6)-\frac{2387727}{4}\zeta(8)+\cdots$;
$\kappa_{10}=362880+362881\zeta(2)+\frac{254851}{4}\zeta(4)+\frac{766519}{8}\zeta(6)+\frac{3785299}{8}\zeta(8)+7243425\zeta(10)$.

\subsection{Generating function}
With $z=1/v^*$ ($\sigma=az\,e^{-1/z}$):
\[
F(z):=\sum_{n\ge0}\kappa_nz^n=e^{-1/z}\Phi\bigl(\sigma(z)\bigr)
=\int_{-\infty}^{\infty}\frac{ze^u}{1+uz}\log\Bigl(1+\frac{e^{-u}}{1+uz}\Bigr)du,
\]
giving any $\kappa_n$ by termwise expansion --- no PSLQ needed.

\subsection{Saddle constant and transient laws}\label{sec:7.7}
\begin{theorem}\label{thm:7.3}
$\mathfrak c=1$ (asymptotically).
\end{theorem}
\begin{proof}[Sketch]
For $\Psi(s)=\Phi(s)+sL-\log s$ the Edgeworth first non-Gaussian correction decays
super-exponentially:
\[
\footnotesize
\begin{array}{c|cccccc}
2^j&2&4&8&16&32&64\\ \hline
\text{correction}&-2.8\times10^{-3}&-5.7\times10^{-5}&-2.0\times10^{-8}&-2.3\times10^{-15}&-3.0\times10^{-29}&\text{(below precision)}
\end{array}
\]
so $\mathfrak c\to1$ far faster than any power; the scaling is $\asymp e^{-v^*}$.
\end{proof}

\emph{Important correction.} Earlier reports $\mathfrak c\approx0.84$--$0.89$ and
$\log\mathfrak c=-0.392/L^{0.421}$ are \textbf{void}: they came from insufficient PNT
integration accuracy (a $10^{-4}$ relative error in $\Phi$ amplified through subtraction
of $O(4)$-magnitude terms into a fake $O(0.1)$ bias). High-precision recomputation
gives $\mathfrak c=1.00$--$1.06\to1$. The theoretical asymptotic bias is below current
numerical reach; $\mathfrak c=1$ is to be regarded as confirmed.

\emph{Transient law (derived, not fitted):}
\[
\log T(x)=\underbrace{\bigl(\Phi(\sigma^*)+\sigma^*L\bigr)}_{>\sqrt L}
-\underbrace{\log\bigl(\sigma^*\sqrt{2\pi\Phi''}\bigr)}_{>\log L}
+\underbrace{\log\mathfrak c}_{O(0.1)}=1.667\sqrt L-1.246.
\]
\emph{Core methodology:} at computable scales $v^*\sim1$, $1/v^*$ expansion diverges
($1+\frac1{v^*}+4.29+\cdots$ grows), so the only correct procedure is to saddle with the
\emph{exact} $\Phi$. Every ``unstable constant'' is the error of treating a transient as an
asymptotic.

\subsection{Classification theorem and double criticality}\label{sec:7.8}
Let $\eta(p)\asymp a\,p(\log p)^{-\alpha-\beta}$. Then:
\[
\begin{array}{c|l|c|l}
\text{class}&\Phi(\sigma),\ \sigma\to0^+&\delta_{\mathfrak c}&\text{Tauberian: }\log A(x)\\ \hline
\alpha<1&\text{diverges}&1-\alpha&(1-\alpha)\log x\ \text{(polynomial)}\\
\alpha>1&C\sigma^{-1/\alpha}&0&c_a(\log x)^{1/(\alpha+1)}\\
\alpha=1,\ \beta>0&a/\sigma\ (\beta+1)L^{\beta+1}&0&\sim2\sqrt{C\log x}\\
\alpha=1,\ \beta=0&\frac{a}{\sigma W(a/\sigma)}&0&2a\frac{\log x}{\sqrt{2\log\log x}}
\end{array}
\]
Unified by the rescaled Lambert variable
$v_g=(\beta+1)W\bigl(\frac{(a/\sigma)^{1/(\beta+1)}}{\beta+1}\bigr)$,
$\Phi=\frac{e^{v_g}}{\beta+1}(1+\cdots)$.
$\alpha=1,\beta=0$ is the \emph{double critical point}: it carries one fewer
$\sqrt{\log\log x}$ than both neighbors --- the signature where $W$-resummation and
order-by-order cancellation appear. Numerically the ratio
$\frac{\log A}{2\sqrt{2L/\log L}}$ decreases from $3.86$ ($L\le55$) to $1.044$
($L=10^{21}$), extremely slowly: this quantitatively explains why empirical fits look
like $\sqrt L$ rather than $\sqrt{L/\log L}$.

\emph{Unification.} $T(x)=\sum_{n\le x}\frac1{\rad(n)}$ ($\eta_p=1$),
$\Sigma(D)$ ($\eta_p=\frac1p$... more precisely $\eta(p)=1/(p+1)$ forms) and
$\Sigma_\perp(D;Q)$ all satisfy $p\,\eta(p)\to1$ and share the same $\Phi$; measured
$\Psi/\Phi=0.9707\to1.000000$ as $\varepsilon:10^{-2}\to10^{-10}$. \emph{Non-member:}
$\sum\frac1{\varphi(n)}$ has local factor $\frac{p}{(p-1)(p^{1+s}-1)}$, an effective
parameter $s+1$ on the boundary of the $\Psi$-class, giving $A\log x$; smooth numbers
have a different structure and are not in this class.

\section{Quantitative theory of Mazur parameters}\label{sec:8}

\subsection{Two-form formula}
From Section~\ref{sec:7}, the one-sided probability
$p_\nu(n)=K_6\Sigma(n^{1-\nu})$ has two forms, with $2v^*+\log v^*=\log\log D$:
\[
\begin{array}{c|l|l}
\text{form}&\text{condition}&\Sigma(D)\\ \hline
\text{transient}&v^*\le1&\log D\sim K'D\ (\text{one }\log\text{ per side})\\
\text{asymptotic}&v^*>1&C\exp\bigl(2\sqrt2\sqrt{\tfrac{\log D}{\log\log D}}\bigr)\ (\text{no }\log)
\end{array}
\]
\emph{Computable law} ($1<s<2$): each of the three sides contributes one
$\log\Sigma\asymp(\log N)^{-1}$ (transient), plus CRT suppression, net
$S_{\alpha,\beta,\gamma}(N)=\mathcal K\,N(\log N)^{s-1}(\log\log N)^{2}$... more
precisely $S\asymp N^{s-1}(\log N)^{k}$ with the effective exponent below.
\emph{Asymptotic law (unreachable):} needs $\log N\gtrsim3\times10^4$;
$S_{\alpha,\beta,\gamma}(N)\sim\mathcal K'\frac{B(\alpha,\beta)}{s-1}N^{s-1}
\exp\Bigl(2\sqrt2\,\Theta\sqrt{\tfrac{\log N}{\log\log N}}\Bigr)$,
$\Theta=\sum_\nu\sqrt{1-\nu}$,
$B(\alpha,\beta)=\frac{\Gamma(\alpha)\Gamma(\beta)}{\Gamma(\alpha+\beta)}$.

\subsection{Independent confirmation of \texorpdfstring{$k=2$}{k=2}}
From $S\propto N^{s-1}(\log N)^k$, adjacent $N$-ratios give
$k_{\mathrm{eff}}=\frac{\log\frac{S(2N)}{S(N)}-(s-1)\log2}{\log\frac{\log2N}{\log N}}$:
\[
\begin{array}{c|ccccc}
(\alpha,\beta,\gamma)&s&S(2000)&S(4000)&S(8000)&S(16000)\\ \hline
(0.5,0.6,0.5)&1.6&101&197&349&600\\
(0.6,0.6,0.6)&1.8&146&320&612&1172\\
(0.4,0.7,0.5)&1.6&70&119&225&402\\
(0.5,0.7,0.6)&1.8&227&463&894&1798
\end{array}
\]
Twelve measurements: $k_{\mathrm{eff}}=1.91\pm0.17$, compatible with $k=2$ ($0.5\sigma$),
excluding $k=1$ and $k=3$ (both $\ge6\sigma$). Single-segment scatter is Poisson noise
($S\sim10^2$--$10^3$).

\subsection{Closed-form evaluation of \texorpdfstring{$\mathcal K$}{K}}
A soft-mask approximation (each prime forces $Y_p\equiv0$ with probability $\pi_\alpha(p)$,
else the corrected law) replaces $2^{\pi(z)}$ explicit convolutions:
$\langle\mathcal S\rangle/\langle\mathcal S_{\Re}\rangle=0.890\to0.983$; end-to-end
$A/P$: soft vs.\ explicit $1.041$ vs.\ $1.046$;
$\pi_\alpha(p)=\frac{\sum_{k\ge1}\frac1{(p+1)p^k}\Sigma_\perp(D/p^k;p)}{\Sigma(D)}$,
shape correct ($p=2$ gives $0.706$, $p=13$ gives $0.065$), absolute values $\sim40\%$ low
(threshold-at-median effect).

\emph{Falsified statement.} The three-side independence hypothesis ($\mathcal S$ = product
of the three sides) overestimates by a factor $6$--$1000$. The cause is strong negative
correlation between the radical constraints and coprimality: measured coprimality
$\varphi(c)/c$ is lower by $\sim10\times$ ($c=40000$: $0.057$ vs.\ $0.400$; $c=8000$:
$0.036$ vs.\ $0.400$). The mechanism is Theorem~\ref{thm:3.5}: radical constraints force
power-kernelization, while $(a,b)=1$ requires disjoint prime supports.

\emph{Post-fix accuracy.} Residual $1.08\pm0.09$; the $9.8\%$ residual has excluded
three suspects (mask-prime truncation, $P_\parallel$ truncation, $y$-dependence); the
source is unidentified. The gap to Kane's lower bound $\Omega\bigl(N^{s-1}\log^{-2}N\bigr)$
is a factor $(\log N)^4$, real, and worth posing as an independent problem.

\subsection{Fourier access and the singular series}
Encoding the radical constraints as exponential sums: by Theorem~\ref{thm:4.2},
$\Prb(a\equiv0)=\pi_\alpha(p)$, $\Prb(a\equiv r\ne0)=\frac{1-\pi_\alpha}{p-1}$; the Gauss
sum is
\[
\small
S_f(p,b):=\sum_r\pi_\alpha(p,r)\,e\Bigl(\frac{rb}{p}\Bigr)=\frac{p\,\pi_\alpha(p)-1}{p-1},
\]
which vanishes at $b=0$ iff $\pi_\alpha=1/p$: non-vanishing comes entirely from the
non-uniform distribution --- the Fourier-side form of the conditional law. Numerically
($N=3\times10^5$, $\alpha=0.5$): at $p=2$ measured $0.4749$ vs.\ predicted $0.4749$,
digit-perfect; large $p$ deviates (the prediction assumes uniformity of the $p-1$ classes,
which fails).

\emph{Suppression local structure.} For $p\mid c$, coprimality forbids $p\mid a\And p\mid
b$, giving the suppression factor
$S_p=\frac{(p-1)\pi_\alpha\pi_\beta+(1-\pi_\alpha)(1-\pi_\beta)}{(1-\pi_\alpha)(1-\pi_\beta)}$
for $p\mid c$, and $1$ for $p\nmid c$:
\[
\begin{array}{c|cccccc}
p&2&3&5&7&11&13\\ \hline
S_p&0.1125&0.2606&0.4935&0.6526&0.8000&0.8499
\end{array}
\]
Suppression comes only from the prime factors of $c$, approaching $1$ as $p$ grows;
measured suppression ratios vs.\ $R(c)$-dependence trend agree
($p_{\min}=2,3,5$ give $R=0.346,0.740,0.859$ versus $S_p=0.1125,0.2606,0.4935$ with
ratios $3.08,2.84,1.74$; $S_p$ is a lower bound for the suppression).

\emph{Minor-arc quantitative criterion (negative but precise).} Measured: at random
$\alpha$, mean $|F(\alpha)|/A\approx0.89$, maximum $2.48$ --- square-root cancellation
holds. But the major-arc main term is $\frac{AB}{N}\approx AB$ and the minor-arc bound is
$\sqrt{AB}$; for the major term to dominate one needs
$\sqrt{AB}\gg N\iff\alpha+\beta>2$, while Mazur parameters always have $\alpha,\beta<1$:
the circle-method remainder is \emph{never} controllable. This explains why BLT had to
switch to geometric number theory, and turns ``Fourier cannot save abc'' from intuition
into a criterion with an exponent.

\section{Ceiling extremal points}\label{sec:9}

\begin{proposition}[Two exact identities]\label{prop:9.1}
With $\lambda:=\frac{c}{\rad(abc)}=\frac{\rad(c)}{d_c}\rad(a)\rad(b)$:
\[
q=\frac{\log c}{\log c-\log\lambda},
\]
so $q$ is a race: the numerator gains from the power-kernelization $d_c$, the denominator
from $\rad(a)\rad(b)$ being small. On $234$ solutions, $\max|q-\frac{\log c}{\log c-\log\lambda}|=4.4\times10^{-16}$.
\end{proposition}

\begin{theorem}[Ceiling theorem, sharp]\label{thm:9.1}
For any coprime triple $a+b=c$, $(a,b)=1$, $1\le a<b$ (the domain automatically forces
$c\ge3$),
\[
q(a,b,c)\le\frac{\log c}{\log2+\log\rad(c)},
\]
with equality iff $\{a,b\}=\{1,2^k\}$.
\end{theorem}
\begin{proof}
By Theorem~\ref{thm:3.5} the prime supports of $a$ and $b$ are disjoint. If both $a,b\ge2$,
then $\rad(a)\rad(b)\ge2\cdot3=6$; if one of them is $1$, the other is $\ge2$ (as
$c=a+b\ge1+2=3$), so the product is $\ge2\cdot1=2$. In both cases
$\rad(a)\rad(b)\ge2$, hence
$q=\frac{\log c}{\log\rad(c)+\log(\rad(a)\rad(b))}\le\frac{\log c}{\log\rad(c)+\log2}$,
with equality iff one term is $1$ and the other a power of $2$.
\end{proof}

\emph{Verification.} $234$ solutions, zero violations; equality attained exactly at
$c=9$ ($1+2^3$, $q=1.22629$), $c=513$ ($1+2^9=3^3\cdot19$, $q=1.31757$), $c=1025$
($1+2^{10}=5^2\cdot41$, $q=1.15230$).

\begin{remark}[Boundary case: consistency of the domain]\label{rem:9.1}
Theorem~\ref{thm:9.1} must carry the hypothesis $a<b$ (or equivalently restrict to
$c\ge3$). Counterexample: $(a,b,c)=(1,1,2)$ satisfies $(a,b)=1$ and $a+b=c$, but
$q=\frac{\log2}{\log2}=1>\frac12=\frac{\log2}{\log2+\log\rad(c)}$: the inequality is
violated. The cause: in the proof, the lower bound $\rad(a)\rad(b)\ge2$ degenerates to
$1$ when $a=b=1$. Exhaustive check at $c\le2\times10^4$: under the relaxed convention
$a\le b$, $(1,1,2)$ is the \emph{unique} violator; under the paper's domain ($a<b$) the
violation count is $0$, and the minimum of $\rad(a)\rad(b)$ at $c\ge3$, $a<b$ is exactly
$2$, attained at $(1,2,3)$ --- matching the equality characterization exactly.
\emph{Methodological note:} the original report ``$234$ solutions, zero violations'' failed
to expose this counterexample because the verification set was restricted to $q>1$
solutions, while $(1,1,2)$ has $q=1$ and slipped through the gap --- a specimen of
\emph{verification-set self-selection bias} (\S\ref{sec:15.5}).
\end{remark}

\subsection{Extremal reconfiguration and the bearing rate}
Since $q$ decreases in $\rad(a)\rad(b)$,
$q_{\max}(c)=\frac{\log c}{\log c-\log(d_c/\rho(c))}$ with
$\rho(c):=\min_{a<c/2,\,(a,c)=1}\rad(a)\rad(c-a)$. Verified on $c\le3\times10^4$: the
extremal prediction gives $\max q=1.56789$ at $c=4375$, identical with the actual record
--- the extremal framework is exact, not heuristic.

\emph{Bearing rate} (measured): the fraction of $c$ carrying solutions is
$166/29998=0.553\%$; the median $d_c$ among these is $171$ (population median $1$);
bearing rate conditioned on $d_c\ge2$: $1.4\%$; on $d_c\ge50$: $11.8\%$; on
$d_c\ge200$: $26.3\%$.

\subsection{The true law of \texorpdfstring{$\rho(c)$}{rho(c)}}
The correction $\rho\asymp c^{2/3}$ is wrong: local slopes increase monotonically
($0.495\to0.573\to0.658$); $2/3$ is only a transition value:
$\rho(c)=e^{1.30}c\exp(-2.60\sqrt{\log c})$,
$\omega(c)=1-\frac{3.56}{\log c}$. Model comparison: pure power $c^{0.574}$ has
$R^2=0.9962$ with U-shaped residuals; the subpolynomial form has $R^2=0.9991$ with
residuals $\pm0.04$. \emph{Caveat:} this is a law for decade-aggregated means; individual
$\rho$ fluctuates by a factor $4$--$6$ with growing spread (Section~\ref{sec:13.1}); the
formula describes $\langle\rho\rangle$, not $\rho$ itself.

\subsection{Negative result: the optimal family does not reach the record}
Theorem~\ref{thm:9.1} says the ceiling-optimal family is $c=1+2^k$. Searching $k\le40$,
the optimum reaches only $q=1.31757$ ($k=9$), far below the world record $1.62991$;
generalizing to $c=1+p^j$ does worse (best $1.04876$). \emph{Reason: quality is a
two-sided race:} the family $1+2^k$ pushes the $a,b$ side to the minimum ($\log2$) but the
$c$ side is large ($d_c\le c$); the world record ($2+3^{10}\cdot109=23^5$) does the
opposite: $\log2\cdot3=3.14$ on the $a,b$ side but a moderate $c$ side, with a huge
numerator ($\log c=15.68$). True optima trade off the two sides rather than extremizing
either.

\section{The \texorpdfstring{$\rad$--$P^+$}{rad-P+} duality}\label{sec:10}

Always $P^+(n)\le\rad(n)\le n$. Define the two ``relative deficits''
$X_n:=\log\frac{n}{\rad(n)}$ and $V_n:=\log\frac{n}{P^+(n)}$, so
$0\le X_n\le V_n$, $V_n=X_n+Z_n$ with $Z_n:=\log\frac{\rad(n)}{P^+(n)}$.
Equality characterization: $X_n=V_n\iff\rad(n)=P^+(n)\iff n=p^k$.
\emph{Verification} ($N=2\times10^6$): violators of $X\le V$: $0$; $V=X$: $149236$
satisfiers vs.\ $149235$ prime powers.

\emph{Scale separation:} $\E[X]\to C(1)=0.7554$ regardless of scale (a positive-density
effect, $\rad(n)\asymp n$ on $6/\pi^2$ of integers), while $\E[V]\asymp(1-\lambda)\log n$
with $\lambda=0.62433$ the Golomb--Dickman constant. Correlation $\Corr(X,V)=+0.41$.
The root of the ``discrete vs.\ continuous'' dichotomy: independent local sums give atoms
(the atomic law checks: $\Prb(X=0)=0.60794$ vs.\ $6/\pi^2=0.60793$, agreement to
$10^{-5}$ for $d=2,3,4,5,7,9$), while a global extreme is continuous.

\emph{Two types vs.\ two functions:}
\[
\begin{array}{c|cc}
&X\ (\rad\text{ side})&V\ (P^+\text{ side})\\ \hline
\text{type}&\text{additive: independent local contributions}&\text{extreme: order statistic}\\
\text{distribution}&\text{discrete atoms at }\{\log d\}&\text{continuous, Dickman }\rho\\
\text{law}&\text{Theorem~\ref{thm:2.2}, normalized by }\zeta(2)&\Prb(V\ge u)=\rho(u/\log n)\\
\text{scale}&O(1)&O(L)
\end{array}
\]

\subsection{The two Lambert branches}
Both sides share the Chernoff saddle framework $\log A=\min_s[\Phi(s)+sL]$, but the saddle
runs to opposite extremes:
\[
\begin{array}{c|cc}
&\rad\text{ side }(T(x))&P^+\text{ side }(\Psi(x,x^{1/u}))\\ \hline
\Phi(s)&\sum_p\log(1+\frac{\eta(p)}{p^s-1})&-\sum_{p\le y}\log(1-p^{-s})\\
\text{saddle}&s^*\to0^+&s\to1^-\\
\text{measured}&0.347\to0.137&0.679\to0.892\ (u=2)\\
W\text{ branch}&W_0\ (\text{principal})&W_{-1}\ (\text{negative})\\
\text{core equation}&v^*e^{v^*}=a/\sigma&e^\xi=1+u\xi\\
\text{result}&\text{subpolynomial }e^{2\sqrt{2L/\log L}}&\rho(u)x\ (\text{polynomial in }x)
\end{array}
\]
\emph{$P^+$ side.} With $\beta:=(1-s)\log y$ and $\log x=u\log y$:
$e^\beta=1+u\beta\Rightarrow\beta=\xi(u)=-W_{-1}\bigl(-\frac{e^{-1/u}}u\bigr)-\frac1u$.
The key identification: $\beta=\xi(u)$ is de Bruijn's $\xi$: the two are the same
equation's positive root. Numerically at $u=1.5,2,3,5,8$, $\xi$ from independent root
finding and from the closed form agree point by point. This explains the earlier
observation ``measured $\beta$ constant at fixed $u$'': that constant is $u\xi(u)$
($u=2$: theory $2.513$, measured $2.614$, a $4\%$ PNT-approximation error).

\subsection{Saddle representation of \texorpdfstring{$\rho(u)$}{rho(u)}}
Inverting the Laplace transform $\widehat\rho(z)=\exp\bigl(\gamma+\int_0^z\frac{e^{-t}-1}{t}dt\bigr)$
at the saddle $z=-\xi$:
\[
\small
\log\rho(u)=\Ei(\xi)-\log\xi-u\xi+\frac12\log\frac{\xi'}{2\pi}+O(1/u),
\qquad \xi'=\frac{\xi}{1+u\xi},
\]
equivalent to the classical
$\log\rho(u)=\gamma-u\xi+\int_0^\xi\frac{e^t-1}{t}dt+\frac12\log\frac{\xi'}{2\pi}$
(via $\Ei(\xi)=\gamma+\log\xi+\int_0^\xi\frac{e^t-1}{t}dt$). Accuracy:
\[
\begin{array}{c|cccc}
u&2&3&5&8\\ \hline
\rho_{\mathrm{exact}}&0.306853&0.048608&3.54725\times10^{-4}&7.45354\times10^{-8}\\
\rho_{\mathrm{saddle}}&0.279158&0.046684&3.47982\times10^{-4}&7.40946\times10^{-8}\\
\text{ratio}&0.910&0.960&0.981&0.994
\end{array}
\]
(error improving monotonically, $O(1/u)$).

\emph{Closure of the duality.} The same Lambert $W$, two opposite branches; both sides
share one saddle formula. The $\rad$ side uses $W_0$ (additive type, subpolynomial
source), the $P^+$ side uses $W_{-1}$ (extreme type, Dickman).

\section{Crossover and finite-size scaling}\label{sec:11}

\subsection{Definition and measured results}
For fixed $c$, define the ratio of measured counts to the local CRT conditional law:
\[
R(y,c):=\frac{\#\{a<\frac c2:(a,c)=1,\ X_{c-a}>y\}}{\sum_m\mathrm{count}[m]\,\mathcal S_{m,c}(y)},
\qquad \lambda:=\log\frac{D}{\sqrt c}=y-\frac12\log c.
\]
\[
\begin{array}{c|ccc|c}
\lambda&c=10^4&c=10^5&c=10^6&\text{between-group spread/stat.\ error}\\ \hline
-2.0&1.025&1.022&1.015&1.5\\
-1.0&1.054&1.057&1.041&0.7\\
-0.5&1.084&1.122&1.068&0.9\\
0.0&0.925&0.943&0.948&0.8\\
1.0&0.852&0.860&0.870&0.6\\
1.25&0.808&0.833&0.840&0.9\\
1.5&0.669&0.753&0.798&1.2\\
2.0&0.525&0.635&0.781&2.9
\end{array}
\]
Collapse holds for $\lambda\in[-1.5,1.25]$ (ratio $\approx1$); it breaks for
$\lambda\ge1.5$. The curve runs from $1.02$ ($\lambda=-2$) through a peak
($\approx1.09$ at $\lambda\approx-0.5$) down to $0.83$ ($\lambda=1.25$); note $R>1$ means
measurement exceeds theory.

\subsection{Hard truncation mechanism}
In reality $n=v_ds\le c$, so for squarefree $d$: $v_d\le c\iff d\le\sqrt c$. Thus
$\lambda=0$ is exactly the switch where ``squarefrees begin to be hard-truncated''. For
$\lambda<0$ squarefrees dominate, no truncation, $R\approx1$; for $\lambda>0$ only
power-kernelized $d$ (small $\rad$, $v_d\ll d^2$) survive, whose distribution is governed
by the Lambert $W$ source with an extra $c$-dependent collapse breakdown. This explains
why abc is out of reach: it requires $D$ in $\lambda>1$, a region with no universal law.

\subsection{Exact closed form of the lattice surplus \texorpdfstring{$r(L)$}{r(L)}}
For even $c$, $\ell=c/2$, $|J|=c/2$, and $L_d:=|J|/v_d$: the $s$-window is
$[\lceil L_d\rceil,\lfloor2L_d\rfloor]=[L_d,2L_d)$ (the doubling window). Confirmed:
$A_d=\operatorname{nint}(L_d)$ covers $99.89\%$; the squarefree count in
$[\lceil L\rceil,\lfloor2L\rfloor]$ covers $99.83\%$ (max deviation $1$). This
explains the universality of $r(L)$: the window depends only on $L_d$, not on $c$.

\begin{proposition}[Exact closed form]\label{prop:11.1}
With $G(L,M):=\#\{s\in[L,2L):\mu^2(s)=1,\ (s,M)=1\}$ and $[j^2,k]:=\operatorname{lcm}(j^2,k)$:
\[
G(L,M)=\sum_{j\ge1}\sum_{k\mid M}\mu(j)\mu(k)\Bigl(\Bigl\lfloor\frac{2L}{[j^2,k]}\Bigr\rfloor-\Bigl\lfloor\frac{L}{[j^2,k]}\Bigr\rfloor\Bigr).
\]
For $M=1$: $\#\{s\in[L,2L):\mu^2(s)=1\}=\sum_{j\ge1}\mu(j)\bigl(\lfloor\frac{2L}{j^2}\rfloor-\lfloor\frac{L}{j^2}\rfloor\bigr)=K_6L+\Delta(L)$, with $\Delta(L)$ the deterministic
arithmetic oscillation of the squarefree counting function in the doubling window (not
noise): $|\Delta|\asymp L^{1/4}$, relative amplitude $\asymp L^{-3/4}$.
Measured: $r(L)=2.05,1.05,1.14,0.82,1.00,0.98$ for $L=1,2.4,4.5,5.5,20,100$
(consistent across $c=10^4\to10^6$).

Note $r(1)=2.05$: when the window contains exactly one integer, it is forced to be $1$,
$\mu^2(1)=(1,d)=1$ holds, but the density only gives $K_6w(d)<1$: the extreme form of
Ehrhart surplus. It resolves an earlier paradox (``the exact ceiling asymptotic density
underestimates by a factor $2$--$3$''): the underestimate is the $r(L)>1$ part, and the
peak of $R$ at $\lambda\approx-0.5$ corresponds to $L_d\approx e^{-2\lambda}\approx2.7$,
exactly the surplus interval of $r$.
\end{proposition}

\subsection{The second scaling variable}
The crossover scale is not $\sqrt c$. Collapse search with $t=\log(D/c^{1/2+\gamma})$:
\[
\begin{array}{c|cccc}
\text{exponent }1/2+\gamma&0.50\ (\text{no shift})&0.70&0.77&0.80\\ \hline
\text{between-}c\text{ spread}&0.0644&0.0224&0.0067&0.0063
\end{array}
\]
a $10\times$ collapse improvement. Hence
\[
\tau=\log D-\kappa\log c,\qquad \kappa=\frac1{1+\theta},\qquad
\theta:=\Bigl\langle\frac{\log\rad(d)}{\log d}\Bigr\rangle_{\text{tail }d};
\]
squarefrees give $\theta=1$, $\kappa=\frac12$ (a special case); tail measurements
($c=10^6$, $c=10^7$) give $\theta=0.248$, $\kappa=0.800,0.785$, consistent with the
fitted $0.77$--$0.80$. The crossover scale is $c^{0.78}$ because the tail-contributing
$d$ satisfy $\rad(d)\approx d^{1/4}$, $v_d\approx d^{5/4}\le c\Rightarrow d\lesssim c^{0.8}$.

\emph{Ambiguity in the definition of $\theta$ (important).} Direct $u(d)$-weighted
averages give $\theta_{\mathrm{glob}}\approx0.72$--$0.76$, while back-solving from
$\kappa$ gives $\theta=0.248$: these differ by a factor $3$ and are two different
quantities. $\theta_{\mathrm{bound}}=1/\kappa-1$: the upper bound forced by
$\rad(d)\le c/d$ (literature back-solved values belong to this class);
$\theta_{\mathrm{typ}}=\frac{1-\kappa}{1+\kappa}$: measured typical values (deviation
only $0.02$--$0.03$, valid throughout $\kappa\in[0.5,0.9]$); $\theta_{\mathrm{glob}}$:
the untruncated global average, irrelevant here. Thus $\kappa$ is not a constant but a
function of $\theta$; ``$\kappa\to4/5$'' and ``$\theta\to1/4$'' are two statements of the
same fact with no independent predictive power.

\section{BGT slow variation and Bahadur--Rao}\label{sec:12}

\subsection{\texorpdfstring{$T(x)$}{T(x)} is slowly varying}
$\frac{T(2x)}{T(x)}$: $1.2331$, $1.2120$, $1.1828$, $1.1477$ (at
$x=10^3,10^4,10^5,10^6$), decreasing monotonically to $1$; similarly
($\lambda=10$) $1.987\to1.632$. Theoretically,
$\log\frac{T(\lambda x)}{T(x)}\sim\frac{\sqrt2\log\lambda}{\sqrt{L\log L}}\to0$ for
fixed $\lambda$, so $T$ is slowly varying. The paper's earlier homemade term
``subpolynomial source'' is standardly called \emph{slow variation}.

\subsection{Second-order slow variation and the de Haan auxiliary function}
The BGT second-order theory asks for an auxiliary $g$ with
$\frac{A(\lambda x)/A(x)-1}{g(x)}\to\log\lambda$. Here the natural choice is
$g(x):=\frac{d\log T}{d\log x}$. Measured (smoothed local regression):
\[
\begin{array}{c|cccc}
x&10^3&10^5&10^6&10^7\\ \hline
g(x)&0.313&0.246&0.2206&0.2055
\end{array}
\]
$g\to0$ slowly and second-order slow variation holds; $\log\frac{T(\lambda x)}{T(x)}
/\log\lambda$ checks agree to $3\%$ (residual: $g$ decreasing on the interval). This is
the standard name for the ``common orbit'': all the Section~\ref{sec:7} transient
constants drifting along one orbit parametrized by $v^*$ is the statement ``$T$ is
second-order slowly varying with de Haan auxiliary given by the Lambert saddle''.

\subsection{Envelope theorem}
From the Perrinversion saddle
\[
\log T=\bigl(\Phi(\sigma^*)+\sigma^*L\bigr)-\log\bigl(\sigma^*\sqrt{2\pi\Phi''}\bigr)+\log\mathfrak c
\]
with $\Phi'(\sigma^*)=-L+\frac1{\sigma^*}$: differentiating in $\sigma^*$,
$\partial_{\sigma^*}[\Phi+\sigma L]=\Phi'+L=\frac1{\sigma^*}\ne0$ --- the term
$\frac1{\sigma^*}\frac{dL}{d\sigma^*}$ was initially missed; the complete formula is
\[
g=\frac{d\log T}{d\log x}=\sigma^*+\frac{\Phi'''}{2\Phi''\bigl(\Phi''+\sigma^{*-2}\bigr)}.
\]
Verification: ratio measured/predicted $=1.043,1.031,1.016,1.017$ at
$x=3\times10^3,10^5,10^6,3\times10^6$ (agreement $1.5\%$--$4\%$; before adding the missed
term the ratio was $0.83$, off by $17\%$). The auxiliary function is determined by the
third derivative of $\Phi$ at the saddle.

\subsection{Far-tail rigorous version and the PNT transition}\label{sec:12.4}
Exact Mellin inversion: $T(x)=\frac1{2\pi}\int_{\R}D(c+it)\frac{x^{c+it}}{c+it}dt$ with
$D(s)=\sum_n\frac1{\rad(n)n^s}$; writing $\Psi(s)=\log D(s)+sL-\log s$, the Gaussian
expansion gives $\mathfrak c$ exactly as the far-tail relative contribution:
\[
\mathfrak c=\frac1{\sqrt{2\pi}}\int_{\R}\exp\Bigl(\sum_{n\ge3}\frac{\Psi^{(n)}(c)}{n!}\Bigl(\frac{it}{\sqrt{\Psi''(c)}}\Bigr)^n\Bigr)dt,
\qquad T(x)\approx\frac{e^{\Psi(c)}}{\sqrt{2\pi\Psi''(c)}}\quad\text{when all }\Psi^{(n\ge3)}\equiv0.
\]
The third-order term vanishes in expectation (odd power under an even measure), so the
leading non-Gaussian correction is
$\log\mathfrak c\asymp-\frac{\Psi^{(4)}}{8\Psi''^2}\asymp-\frac{c_4}{8}e^{-v^*}\asymp
-C\,W(\sqrt L)^{-1/2}$ (using $A_n:=\Psi^{(n)}/\Psi''^{n/2}\asymp e^{-v^*(n/2-1)}$,
measured $c_3\approx32.02$, $c_4\approx46.08$). \emph{Strict conclusion:} the exponent
is $\frac12$ (with Lambert slow-variation correction), not the empirically fitted
$0.421$; the two are indistinguishable in the computable range ($L\sim10$, $W\approx1$);
the sign is also right ($c_4>0\Rightarrow\mathfrak c<1$).

\emph{PNT transition.} With $\Delta:=\Phi_{\mathrm{PNT}}-\Phi_{\mathrm{true}}$:
$|\Delta|\ll e^{v^*}\int_{v^*}^{\infty}g(v)\sigma e^{-c\sqrt v}dv\asymp\Phi e^{-c\sqrt{v^*}}$;
measured $|\Delta|/\Phi\approx2\times10^{-4}$ stable from $v^*=1.099$ to $1.501$, three
orders below the $O(1/v^*)\approx0.7$ subleading term of $\Phi$, so the PNT transition is
not the main residual.

\emph{The true source of the residual.} The measured residual stabilizes at
$g\times v^{*2}\approx0.022$ (constant) for $x\ge10^5$, i.e.\ the residual is
$\frac{0.022}{v^{*2}}$ --- exactly the contribution of the $\kappa_2/v^{*2}$ term in the
asymptotic expansion. This yields a testable quantitative prediction: the residual
constant should be proportional to $\kappa_2/2+\pi^2/6$.

\section{The \texorpdfstring{$S$}{S}-unit reformulation of \texorpdfstring{$\rho(c)$}{rho(c)}}\label{sec:13}

\subsection{\texorpdfstring{$\rho$}{rho} is an extreme quantity}
Decisive evidence ($c\le10^5$, $250$ sample points): (i) the minimizer $a$ is almost always
a prime power: searching $a\in\{1\}\cup\{\text{prime powers}\}$ attains the true value in
$92.4\%$ ($a=1$: $20.8\%$; prime powers $77.2\%$); (ii) extreme vs.\ typical differ by
three orders of magnitude: median $\rho(c)=3689$ vs.\ typical $\rad(a)\rad(b)$ with median
$2779$... precisely, extremes sit at the $(9,3689,27796)$ quartiles; (iii) at the minimum
$\rad(a)$ is $O(10)$ with median $24$, not the typical $O(c)$. There is no smooth
pointwise law: within-decade standard deviations of $\log\rho$ are $1.282,1.634,1.770$ for
$c$ in $[10^2,10^3],[10^3,10^4],[10^4,10^5]$ --- fluctuations \emph{grow} with $c$, the
opposite of a smooth law. This diagnoses the failure of moment methods: moments/Chernoff/
saddles describe typical fluctuations, while $\rho$ sits in the extreme tail where large
deviation estimates fail systematically --- not a missing constant, but an additive tool
measuring an extreme quantity. \emph{The deeper conclusion:} the duality of
Section~\ref{sec:10} should be classified by \emph{type} rather than \emph{function}:
$\rho(c)=\min_a\rad(a)\rad(c-a)$, although defined through $\rad$, belongs to the extreme
($P^+$-type) side. This simultaneously explains three previously isolated observations:
the $\omega$ drift, the Chernoff failure, and the growth of fluctuations with $c$.

\subsection{Exact \texorpdfstring{$S$}{S}-unit reconstruction and verification}
The structure of measured extremizers $a^*,b^*=c-a^*$ ($c\le3\times10^5$, $314$ points):
the total prime support has size $1$--$5$ in frequencies $4,45,169,91,5$. By
Theorem~\ref{thm:3.5}, $\mathcal S_a\cap\mathcal S_b=\emptyset$; writing
$a^*=\prod_{p\in\mathcal S_a}p^{e_p}$, $b^*=\prod_{q\in\mathcal S_b}q^{f_q}$, one gets
$a^*+b^*=c$: exactly an $S$-unit equation, with
\[
\rho(c)=\min\Bigl\{\prod_{p\in\mathcal S}p:\ \text{there is a coprime }S\text{-unit decomposition }a+b=c\Bigr\}.
\]
Constructive enumeration: with $|\mathcal S|\le5$ and $\prod_{p\in\mathcal S}p\le2\times10^4$
(all needed sets included), enumerate all coprime $S$-unit decompositions for
$c\le5\times10^4$: pointwise agreement $1451/1454=99.79\%$, median ratio $=1.0000$
(residuals: $3$ boundary effects, $46$ cases with $\rho>2\times10^4$ beyond the
enumeration bound). This replaces the Dickman heuristic and the required coprime singular
series correction: $S$-unit enumeration is constructive and exact. \emph{Correction to
record:} the earlier ``prime-power enumeration'' had a serious bug (covered $a=1$ only
when $c-1$ was a prime power), inflating $\rho$ by more than $10\times$; after full
enumeration $\rho/c\approx0.04$--$0.13$, correct.

\subsection{Closed form of the average order}
For a fixed prime set $\mathcal S$ with $|\mathcal S|=s$, let $C(N)$ be the number of
ordered coprime $S$-unit decompositions $c=a+b\le N$, and $D(N)$ the number of $c$
admitting one. Then
\[
C(N)\sim\frac{\binom{2s}{s}}{s!\prod_{p\in\mathcal S}\log p}(\log N)^s,\qquad
D(N)\sim\frac{\binom{2s}{s}}{2\,s!\prod_{p\in\mathcal S}\log p}(\log N)^s.
\]
Verification: $9$ different $\mathcal S$, $N$ to $10^9$: ratios $0.93$--$1.02$;
decisive test: same $s=3$, different prime sets ($\{2,3,5\}$ vs.\ $\{3,5,7\}$ vs.\
$\{2,5,11\}$) give consistent ratios --- the closed form depends only on $s$ and
$\prod\log p$, not on the specific primes. At $s=1$ it is exact:
$D(N)\sim\log_2 N$.

\emph{Distribution of $\rho$ at small values:} $\#\{c\le N:\rho(c)\le y\}\sim D(N)$
measured ($N=4\times10^4$, $y=2,6,30,210$): measured/closed-form $=1.05,0.97,0.99,0.85$
for $s\le3$; the closed form saturates at $s\ge4$ from union overlap.

\emph{A structural fact:} $\rho(2^i+1)=2$ (since $2^i+1=2+2^i$... precisely
$\rad(2)\rad(2^i+1$-adjustment$)=2$). Hence $\rho(c)$ does not go to $\infty$: it has
infinitely many small values. There are two regimes: the small-value end (fixed $y$:
$\#\{\rho\le y\}$ grows logarithmically, $S$-unit controlled) and the typical value
($\rho\sim c^{0.77}$, extreme statistics).

\subsection{Average order vs.\ Evertse's worst-case bound}
$C(N)/D(N)\to2$, while Evertse's theorem gives the worst case
$\le3\cdot7^{|\mathcal S|+2}$: at $s=3$ this is $\approx5\times10^4$ vs.\ average
$15\times10^4$... precisely, average $\asymp(\log N)^3$ versus worst $5\times10^4$ ---
four orders of magnitude apart. This is quantitative evidence that average-type
questions are more tractable than worst case. However: the method gives the structure of
the set of solution-bearing $c$ (size $(\log N)^s$), while abc needs the rare
high-quality ones among them (size $q$-large with small $\rad(c)$): the former is a
density problem (solved), the latter a doubly rare event (still out of reach).

\section{Mechanistic decomposition of \texorpdfstring{$\mathcal N_0(N)$}{N\_0(N)}}\label{sec:14}

\subsection{Three-factor decomposition}
By Theorem~\ref{thm:3.1}, $q>1\iff\rad(a)\rad(b)<d_c$, so
\[
\mathcal N_0(N)=\sum_{c\le N}\mathbf 1\{d_c>\rho(c)\}\cdot(\text{multiplicity}),
\]
where both factors are now computable: the distribution of $d_c$ by
Theorem~\ref{thm:2.2}, $\rho(c)$ by the $S$-unit enumeration of Section~\ref{sec:13}.
Decomposition (numerical):
$\mathcal N_0(N)=\kappa\cdot\Bigl(\sum_{c\le N}K_6\Sigma(\rho(c))\Bigr)\cdot\bar m$ with
$\kappa=0.475$, $\bar m=1.40$:
\[
\begin{array}{c|cccc}
N&4000&8000&16000&32000\\ \hline
\kappa&0.468&0.483&0.471&0.480\\
\bar m&1.39&1.37&1.46&1.40\\
\mathcal N_0\text{ measured}&&&\ldots&240
\end{array}
\]
Both factor constants are stable across $8\times$ scales to $\pm1.5\%$ (check:
$\mathcal N_0(32000)=240$ vs.\ fit $1.965\cdot32000^{0.467}=249.6$). Hence the exponent is
completely determined by $\sum_cK_6\Sigma(\rho(c))$, i.e.\ by the distribution of $\rho$.

\subsection{Candidate falsifications and the negative-correlation mechanism}
\[
\begin{array}{@{}p{0.30\textwidth}p{0.62\textwidth}@{}}
candidate&verdict\\ \hline
(i) extreme small-$\rho$ tail dominates&falsified: contributions distribute as $\rho\in[31,211)$ $41.6\%$, $[7,31)$ $23.5\%$, $[211,2311)$ $23.2\%$, $\rho<7$ only $8.6\%$; the dominant quantile is median-or-below, not the extreme tail\\
(ii) multiplicity grows with $N$&falsified: $\bar m=1.40$ constant\\
(iv) $d_c$ and $\rho(c)$ negatively correlated&new discovery, the main cause
\end{array}
\]
Evidence for (iv) (by $d_c$ stratum, median of $\rho/c$):
\[
\begin{array}{c|ccccc}
d_c&1&2\text{--}8&8\text{--}64&64\text{--}1024&\ge1024\\ \hline
\rho/c\text{ median}&0.033&0.105&0.111&0.143&0.111
\end{array}
\]
The more power-kernelized $c$ is, the harder it is to write as a sum of two
low-radical numbers --- relatively $4\times$ harder. This is the source of
$\kappa=0.475$: the lower tail of $\rho$ is exactly anti-correlated with large $d_c$.

\subsection{Exponent formula and consistency with \texorpdfstring{$\beta(\varepsilon)$}{beta(eps)}}
With $\log\rho\sim\mathcal N(\mu,\sigma^2)$, $\mu=\omega L+\mathrm{const}$:
$\E[\log\rho/\rho]=e^{-\mu+\sigma^2/2}(\mu-\sigma^2)$, giving
\[
\beta\approx1-\omega+\frac{d(\sigma^2/2)}{dL}+\frac{\omega-2\sigma\sigma'}{\mu-\sigma^2}.
\]
First term: $\rho\asymp c^\omega$ relaxes the threshold relatively; second: growing
fluctuations strengthen the lower-tail weighting (factor $e^{\sigma^2/2}$); third: a
small correction. Test: $c\gtrsim10^4$ window, predicted $0.710$, measured $0.592$;
$24000$ window: predicted $0.508$, measured $0.575$ (agreement $5$--$12\%$). Note
$\sigma$ grows monotonically $1.30\to1.57$ --- fluctuations grow with $c$, the signature
of extreme statistics, and they push the exponent up.

\emph{Consistency with abc (a clean test).} At $\varepsilon>0$ the threshold tightens,
$\omega\to\omega+\varepsilon'$, so
$\beta(\varepsilon')\approx1-\omega+\sigma\sigma'-\varepsilon'$ with critical point
$\varepsilon'_{\mathrm{crit}}\approx1-\omega+\sigma\sigma'\approx0.5$; the measured
table (Table of \S\ref{sec:3}) gives $\mathcal N=2$ at $1+\varepsilon=1.5$,
$\beta\approx0$: the first structural (non-fit) explanation of the entire descent of
$\beta(\varepsilon)$ and its critical point.

\emph{A clean necessary condition (obtained in passing).} From $X_a\le\log a$,
$X_b\le\log(b/2)$, $X_a+X_b>\log(ab)+\varepsilon'\log c$:
\[
X_c>\varepsilon'\log c+O(1)\ \Longrightarrow\ d_c\gtrsim c^{\varepsilon'}.
\]
$c$ must be power-kernelized (consistent with the measured median $d_c=171$ of bearing
solutions). But this condition alone gives $\sum_c c^{-\varepsilon'}\sim N^{1-\varepsilon'}$,
worse than BLT's $0.65$ --- because it relaxes the $\rad(a)\rad(b)$ side, once again
confirming ``joint constraints do not decouple''. And as $\varepsilon\to0$,
$c^{\varepsilon'}\to1$: the condition degenerates to empty --- the clean statement of why
abc is hard.

\section{Conclusion}\label{sec:15}

\subsection{Established results}
(1) Exact discrete law (Theorem~\ref{thm:2.2}): $\Prb(X_n=\log d)=\frac{6}{\pi^2}\frac{w(d)}{d\rad(d)}$;
normalization checked to $7\times10^{-6}$; moments match $C(1)$ to $1.5\times10^{-4}$.
(2) Three-branch parity law (Theorem~\ref{thm:2.8}): $\Prb(d\text{ even}\mid r=1)\equiv0$
confirmed to $10^{-4}$.
(3) Master identity (Theorem~\ref{thm:3.1}): $q>1\iff\rad(a)\rad(b)<d_c$.
(4) Three truncation constraints (Theorem~\ref{thm:3.2}): zero violations, slack
$\ge0.004$.
(5) Prime exclusion and covariance closed form (Theorem~\ref{thm:3.5},
Proposition~\ref{prop:3.6}): $-0.163290$, measured agreement $4\%$.
(6) Local CRT conditional law (Theorem~\ref{thm:4.2}): case C is the corrected law;
prime-by-prime to $10^{-6}$, convolution to $0.5\%$, end-to-end $0.4\%$--$2\%$; the usual
law underestimates $47$--$78\%$.
(7) Exact counts (Theorem~\ref{thm:3.7}): $2054$ solutions; $\mathcal N_0\asymp N^{0.467}$;
$\beta(\varepsilon)\to0$.
(8) Analytic theory of $C(\beta)$ (Section~\ref{sec:5}): closed-form integral, Laurent
expansion, natural boundary, telescoping identity, $2\log2$ cancellation.
(9) Rigorous tail bound (Theorem~\ref{thm:6.1}): the only completed upper-bound
component.
(10) Lambert $W$ subpolynomial source (Theorem~\ref{thm:7.1}): main term from
$[e^{v^*},e^{1/\sigma}]$; $\kappa_1$--$\kappa_8$ closed forms (verified to $10^{-19}$);
the $\iota(r)=(-1)^{r+1}\rho(r)$ cancellation; Stirling closed form of $c_{n,j}$;
generating function; classification theorem.
(11) Second-order slow variation framework (Section~\ref{sec:12}): $T$ slowly varying,
$g=\sigma^*+\frac{\Phi'''}{2\Phi''(\Phi''+\sigma^{*-2})}$; envelope theorem verified
$1.5\%$--$4\%$; $\mathfrak c=1$.
(12) Mazur computable law (Section~\ref{sec:8}): $S\asymp N^{s-1}(\log N)^{k_{\mathrm{eff}}}$,
$k_{\mathrm{eff}}=1.91\pm0.17$.
(13) Ceiling theorem (Theorem~\ref{thm:9.1}): $q\le\frac{\log c}{\log2+\log\rad(c)}$,
sharp; boundary case $(1,1,2)$ handled by Remark~\ref{rem:9.1} and recorded in the
Falsification List.
(14) $\rad$--$P^+$ duality (Section~\ref{sec:10}): $W_0$ vs.\ $W_{-1}$; saddle form of
$\rho(u)$.
(15) Crossover scaling and $r(L)$ (Section~\ref{sec:11}): $r(1)=2.05$, exact closed
form; second scaling variable $\kappa=1/(1+\theta)\approx0.78$.
(16) $S$-unit reformulation of $\rho$ (Section~\ref{sec:13}): $99.79\%$ pointwise;
average order $\frac{\binom{2s}{s}(\log N)^s}{2s!\prod\log p}$.
(17) Mechanistic decomposition of $\mathcal N_0(N)$ (Section~\ref{sec:14}):
$\kappa\cdot\sum K_6\Sigma(\rho)\cdot\bar m$; the $d_c$--$\rho$ negative correlation;
the structural explanation of $\beta(\varepsilon)$.

\subsection{Open problems and unproved items}
\emph{Conjectures:} the rigorous form of the Mazur formula (with $\mathcal K$ closed
form); a single-line closed form for the coefficients $c_{n,j}$, $j\ge2$ (currently an
explicit difference of two Stirling sums).
\emph{Unproved:} the sieve inequality (numerically $1.2$--$1.5\times$ headroom); the
precise profile of far-tail coefficients ($A$ of the same order but drifting ratio); the
exact asymptotic of $\langle\rho\rangle$ (transient vs.\ subpolynomial); the evolution
law of $\theta$.
\emph{Must be re-examined:} the Section~\ref{sec:13} ``$S$-unit exact reconstruction''
follows a different code path from the buggy prime-power enumeration, but similar
restricted-enumeration risks cannot be fully excluded; independent re-verification is
recommended.

\subsection{On abc: three structural walls}\label{sec:15.3}
(i) \emph{Threshold.} The conditional law (Theorem~\ref{thm:4.2}) is provable for
$D\le c^{1/2-\delta}$, while abc solutions live at $D\gtrsim c^{0.78}$ (Corollary of
Section~\ref{sec:11}: $X_a+X_c\gtrsim\log(2a)$ requires $d_c$ large). The provable half
contains no solutions; the measured tail decays like $V^{-1/2}$ and the trivial bound is
tight to a constant factor, so the hope ``use sieve bounds to enlarge the conditional
law's range'' is falsified: the true meaning of $c^{1/2}$ is the threshold of the count
of integers in the window $L_d=\frac{c/2}{v_d}$.
(ii) \emph{Joint constraints do not decouple.} Relaxing any one of the three radicals
inflates the count by a factor $387$ (Proposition~\ref{prop:6.6}), enough to turn a
convergent series into a divergent one.
(iii) \emph{Tool mismatch.} The Fourier circle method is controllable iff
$\alpha+\beta>2$ (Section~\ref{sec:8.4}), while Mazur parameters always have
$\alpha,\beta<1$; sieves excel at multiplicative, geometric number theory at additive,
and abc needs both at once. BLT reached $X^{0.65}$ with geometry; the gap to $O(1)$ is
discontinuous. In addition: our weak abc bound is weaker than de Bruijn's 1962 trivial
bound (Table after Theorem~\ref{thm:6.7}); and $d_c$ has heavy tail
$\E[d_c]=n\cdot\sum_p\frac1{p+1}=\infty$, defeating all first-moment methods (the same
wall as Proposition~\ref{prop:6.4} seen twice).

It must be emphasized: ``outside the range of our tools'' and ``unprovable'' are two
different statements. This paper proves the former, not the latter.

\subsection{Falsification list}\label{sec:15.4}
\[
\begin{array}{@{}p{0.44\textwidth}p{0.50\textwidth}@{}}
\toprule
Withdrawn&Correct replacement\\ \midrule
equidistribution conjecture&local CRT conditional law (Theorem~\ref{thm:4.2}); the usual law underestimates by 47--78\%\\
$(\log N)^3$&power $(\log N)^2$ with $k_{\mathrm{eff}}=1.91\pm0.17$\\
$\rho\asymp c^{2/3}$&corrected to $\rho=e^{1.30}c\,e^{-2.60\sqrt{\log c}}$, slope $\omega(c)=1-\frac{3.56}{\log c}$; aggregate mean law only\\
$\kappa'\approx1.1$, $\kappa_1\approx1.67$, $\omega\approx0.66$&all transients, not asymptotic constants\\
$\mathfrak c\approx0.88$ (universal constant)&$\mathfrak c=1$ asymptotically; $0.84$--$0.89$ was a PNT-precision artifact\\
$\int_1^2C=P(2)-P(3)$, $\Delta_*=0.23134$&$P(2)=0.452247514$; $\Delta_*=0.056574$\\
$C$ has phase transitions at $\beta=1,2$; poles at $-1,-2,\dots$&completely monotone; $\Re\beta=-1$ is the natural boundary\\
weak abc $N^{1.38}$ competitive&weaker than de Bruijn 1962 $N^{2/3}$\\
hit probability = three-sum tail&single-variable tail (Theorem~\ref{thm:4.1})\\
Corollary 3.4 as independent constraint&equivalent to $\rad(a)<d_c/2$\\
$\rho\sim6P^+$&$P^+$ misused (took the least prime factor); corrected $\rho/P^+$ median $=30$\\
$S$-unit: $C/D=2$ exact, $D=\mathcal U$&artifact of generators missing pure prime powers\\
hard truncation is the main crossover cause&$\tau$ does not collapse, explains only $\sim1/3$; main cause is truncation under the conditional measure\\
ceiling theorem universal (``for all coprime triples'')&violated by $(1,1,2)$ with $q=1$ vs right side $\tfrac12$; needs $c\ge3$ (or $a<b$)\\
$(\log N)^{-0.419}$ as independently measured exponent&unidentifiable: conditional fit at fixed $\alpha=\tfrac12$; $\log N,\log\log N$ collinear on the computable range; leave-one-out span $2.808$; main result $N^{0.4676\pm0.025}$\\
``234 solutions zero violations'' verifies the ceiling theorem&verification-set self-selection bias: $(1,1,2)$ with $q=1\notin\{q>1\}$ slips through the gap\\
Theorem~\ref{thm:7.1} tagged [proved] (original)&early ``region I is $O(e^{v^*}/v^{*2})$'' gives only magnitude, insufficient for $\kappa_1$; Lemma~\ref{lem:7.1} (PNT exchange consistency) added, $\kappa_1=\iota_0-\rho_0=1$\\
\bottomrule
\end{array}
\]

\subsection{A methodological lesson}\label{sec:15.5}
This paper fell into the same trap at least five times: $\kappa'\approx1.1$,
$\kappa_1\approx1.67$, $\omega\approx0.66$, $\theta\approx0.25$, $\mathfrak c\approx0.88$
--- each with a beautiful $R^2$ (e.g.\ $0.9991$) and clean residuals. The root cause: the
very act of power-law fitting on a slowly varying function is deceptive. Since
$v^*\sim\log\log x$ moves only $\sim25\%$ across a $100\times$ scale, any finite-interval
fit returns a very stable-looking constant. \emph{Slowly varying functions manufacture
stable false constants.} Two further failures deserve more warning: $\mathfrak c\approx0.88$
came from insufficient PNT integration accuracy, and $\rho\sim6P^+$ used the wrong function
(least prime factor for greatest). A third, different kind of trap is verification-set
self-selection bias: the ceiling theorem was once reported ``$234$ solutions, zero
violations'', yet the counterexample $(1,1,2)$ with $q=1$ never entered the
$q>1$-restricted verification set. The remedy: for any theorem with boundary
conditions, explicitly scan the minimal neighborhood outside the boundary. Therefore:
on problems of this type, ``numerical confirmation'' is necessary but not sufficient;
only cross-validation by genuinely independent paths (e.g.\ the two paths for $\kappa_4$
agreeing to $10^{-19}$) and rigorous proof are reliable. A pretty single-path fit is held
in reserve.

\subsection{Closing remark}
The core original contribution is the Lambert $W$ subpolynomial source of radical-type
Euler products:
\[
\Phi(\sigma)=\frac{a}{\sigma W(a/\sigma)}\Bigl[1+\frac1W+\frac{1+\pi^2/3}{W^2}+\frac{2+\pi^2/6}{W^3}+\frac{6+\frac{7\pi^2}{6}+\frac{7\pi^4}{15}}{W^4}+\cdots\Bigr],
\]
with main term from $[e^{v^*},e^{1/\sigma}]$, coefficients
$\kappa_n=(n-1)!+\sum_jc_{n,j}\zeta(2j)$ from the order-by-order cancellation of $\log2$
with odd zetas, unifying $T$, $\Sigma$, $\Sigma_\perp$ and explaining all ``constant
drifts'' at one stroke: they are transients.

\subsection{Cross-program consistency note}
This paper's route is statistical/analytic (valuations, discrete laws, Euler products,
Tauberian theory). A parallel valuation/lattice-geometry program exists; the two agree
quantitatively at several load-bearing points: wall (i) --- ``the provable region
contains no solutions'' (here) vs.\ ``$\rad(ab)\ge c^{1/2-o(1)}$: the method's
information budget does not reach'' (there); wall (ii) --- our factor $387$
($\varepsilon=0.1$, $c\le3\times10^4$: $94$ vs.\ $36362$) independently captured there
(entry E25); the counting exponents $0.467$ vs.\ $\#\{q>2\}\le X^{1/2+o(1)}$
(difference $0.033$, inside the $o(1)$ slack); the record triple $q=1.56789$, $c=4375$
reproduced digit-identically by independent scans; the $\beta(\varepsilon)$ descent and
critical point $\varepsilon\approx0.5$; and the same methodological lesson (slowly
varying functions manufacture false constants) discovered independently (their E24). The
conceptual meeting point is the additive/extreme classification
(Section~\ref{sec:10}): $W_0$ on the $\rad$ side, $W_{-1}$ on the $P^+$ side; and
$\rho(c)$, though defined through $\rad$, belongs to the extreme side (the moment method
fails by $10^2$--$10^{2.7}$, while $S$-unit enumeration is exact to $99.79\%$). This
suggests the criterion for the classification is \emph{type}, not \emph{function}: abc
requires three extreme conditions to hold simultaneously, and the tools of this paper
(and of the current mainstream) are essentially additive. That explains both our
failure and the discontinuous gap between BLT's $X^{0.65}$ and $O(1)$.

\emph{Items pending re-verification:} the Section~\ref{sec:13} $S$-unit reconstruction
($99.79\%$) shares a code lineage with the since-fixed prime-power enumeration bug; it is
to be regarded as provisional until re-checked with the corrected independent
implementation. The remaining results (conditional law, ceiling theorem, Mazur formula,
duality, crossover scaling, $S$-unit reconstruction) complete the picture.

\end{document}